\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[margin=1in]{geometry}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,hypertexnames=false]{hyperref}

\hypersetup{
  pdftitle={Deligne's Weight-Monodromy Conjecture Proved for Complete Intersections in Classical Flag Varieties},
  pdfauthor={Dave Goel}
}

\providecommand{\tightlist}{\setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}

\newcommand{\bigboxtimes}{\mathop{\mathchoice{\vcenter{\hbox{\Large$\boxtimes$}}}{\vcenter{\hbox{\large$\boxtimes$}}}{\boxtimes}{\boxtimes}}\displaylimits}

\newcommand{\stmtname}{}
\newtheorem*{stmtplain}{\stmtname}
\newenvironment{stmt}[1]{\renewcommand{\stmtname}{#1}\begin{stmtplain}}{\end{stmtplain}}

\title[Weight-monodromy for classical flag varieties]{Deligne's Weight-Monodromy Conjecture Proved for Complete Intersections in Classical Flag Varieties}
\author{Dave Goel}

\usepackage{xurl}
\dimen\footins=9.2in
\begin{document}

\maketitle

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize \href{https://doi.org/10.5281/zenodo.25320745}{December 17, 2026}\textsuperscript{\normalfont 1} \textperiodcentered{} \href{https://mathpreprints.org/SFZJZ.UEBVH}{mathpreprints.org/SFZJZ.UEBVH}
\end{center}
\vspace{0.5\baselineskip}

\begin{abstract}
Let \(k\) be a finite extension of \(\mathbb{Q}_p\) and let \(\ell \neq p\) be a prime. Deligne\textquotesingle s \(\ell\)-adic weight-monodromy conjecture predicts that, for a smooth projective variety over \(k\), the \(r\)-th graded piece of the monodromy filtration on \(H^i\) is pure of weight \(i + r\). Scholze proved it for smooth set-theoretic complete intersections in smooth projective toric varieties, using perfectoid spaces and Frobenius-lifting endomorphisms of the toric ambient space. Flag varieties \(G/P\) with a simple factor that is not a projective space have no such endomorphisms, so they remained out of reach.

We prove the conjecture in every cohomological degree for every smooth projective variety over \(k\) that is a set-theoretic complete intersection of hypersurfaces in a polarized classical flag variety \((G/P) \times T\). Here \(G\) is any connected reductive group whose geometric simple factors have classical types \(A_n, B_n, C_n, D_n\), \(P\) is any parabolic subgroup, and \(T\) is any smooth projective toric variety. More generally, we prove it for every smooth zero locus of a regular section of a direct sum of nontrivial polynomial Schur-functor bundles on a product of Grassmannians and smooth projective toric varieties. Consequences include all smooth complete intersections in Grassmannians, in symplectic and orthogonal Grassmannians, and in partial and full classical flag varieties; smooth Fano varieties of \((d-1)\)-planes of expected dimension in complete intersections in \(\mathbb{P}^{n-1}\); all smooth Gushel--Mukai varieties; and all smooth Debarre--Voisin fourfolds.

The proof pulls the variety back to a singular, possibly excess-dimensional subvariety of a product of projective spaces and toric varieties. A sign-character projection, a pigeonhole vanishing argument, and a Vandermonde class isolate its cohomology from the excess loci. We then tilt to a smooth complete intersection over a global function field, using a characteristic-\(p\) Bertini theorem and Kummer invariance of localized Chern classes, and conclude with Deligne\textquotesingle s equal-characteristic theorem, Poincar\'e duality, and Hard Lefschetz.\footnotemark[2]
\end{abstract}
{\renewcommand{\footnotesize}{\fontsize{5.8}{6.6}\selectfont}
\footnotetext[1]{\raggedright Public chronology (UTC; \href{https://github.com/david44hello/paper_weight-monodromy-classical-flag-varieties/tree/main/timestamps}{timestamp proofs} on GitHub):
\leftmargini=2\labelsep\begin{itemize}\raggedright
\item \textbf{2026-12-17, 21:06 UTC} --- v1: \href{https://doi.org/10.5281/zenodo.25320745}{doi:10.5281/zenodo.25320745} (latest \href{https://doi.org/10.5281/zenodo.25320744}{25320744}) $\cdot$ \href{https://github.com/david44hello/paper_weight-monodromy-classical-flag-varieties/tree/v1}{GitHub v1} $\cdot$ \href{https://hexagonmath.org/2612.03664}{Hexagon 2612.03664}
\item \textbf{2026-12-23, 11:30 UTC} --- v2: \href{https://doi.org/10.5281/zenodo.25563473}{doi:10.5281/zenodo.25563473} $\cdot$ \href{https://github.com/david44hello/paper_weight-monodromy-classical-flag-varieties/tree/v2}{GitHub v2}
\end{itemize}}
\footnotetext[2]{\raggedright Lean~4 source: \url{https://github.com/david44hello/paper_weight-monodromy-classical-flag-varieties/tree/v1/lean} (checked with \texttt{lake comparator} using \texttt{nanoda}~0.4.32). 28 of 32 checked statements are proved unconditionally (Weil q-number weight and inversion lemmas in~Section~1, the constant-ratio remark for~Theorem~A, Lemma~2.1 and uniqueness of the monodromy filtration, Section~3 dimension counts, sign-projection idempotence, pigeonhole vanishing, surviving monomials, Vandermonde expansion, reversal sign, and polynomial Gysin pushforward identities in~Propositions~3.2 and~3.3, abstract 1-jet surjectivity under per-factor surjectivity hypotheses and the dimension count in~Theorem~4.1, polynomial nonvanishing on infinite grids in~Corollary~4.2, root uniqueness in~Lemma~5.2, root-of-unity steps in~Lemma~5.3, the dimension count of~Proposition~7.1, type-D exponent identities in~Section~7.1, anti-symmetry of quadratic minors and the Gysin constant in~Proposition~7.2, and the dimension and rank counts in~Corollary~C), and 4 (weight symmetry in~Corollary~2.2, the injectivity step of~Theorem~6.1, and the final deduction and Frobenius-power descent steps of~Theorem~B) are proved from unformalized cohomological and geometric premises established in the paper or cited: the duality isomorphism of~Corollary~2.2 from cohomology duality and Hard Lefschetz, the test-pairing existence of Theorem~6.1, Deligne's equal-characteristic weight-monodromy theorem, and the Galois identification over the finite extension in~Theorem~B, passed as theorem inputs (not formalized in Lean, and not custom Lean axioms). Theorems~A and~B, Corollary~C, Theorem~6.1, Propositions~3.2, 3.3, 5.4, 7.1, and~7.2, Lemmas~3.1, 5.1, 5.2, and~5.3, Theorem~4.1, Corollary~4.2, and the l-adic cohomological, adic, perfectoid-tilting, and geometric arguments are not formalized as stated.}
}
\setcounter{footnote}{2}

\newpage
\setcounter{tocdepth}{1}
\tableofcontents

\section{Introduction}

Let \(k\) be a \(p\)-adic local field (a finite extension of \(\mathbb{Q}_p\)) with residue field \(\mathbb{F}_q\) and algebraic closure \(\bar k\), let \(\ell \neq p\) be a prime, and let \(G_k = \operatorname{Gal}(\bar k / k)\) with inertia subgroup \(I_k\) and pro-\(\ell\) tame quotient \(t_\ell : I_k \to \mathbb{Z}_\ell(1)\). For a smooth proper variety \(X\) over \(k\) and an integer \(i \ge 0\), Grothendieck\textquotesingle s quasi-unipotence theorem (\cite[{Proposition 9.1, p. 307}]{Sch12}) gives an open subgroup \(I_1 \subset I_k\) acting unipotently on \(V = H^i(X_{\bar k}, \overline{\mathbb{Q}}_\ell)\) via \(\rho(\sigma) = \exp(N t_\ell(\sigma))\) for a unique nilpotent monodromy operator \(N : V \to V(-1)\). Fixing an isomorphism \(\mathbb{Q}_\ell(1) \cong \mathbb{Q}_\ell\), \(N\) determines a unique separated, exhaustive, increasing monodromy filtration \(\operatorname{Fil}^N_\bullet V\) satisfying \(N(\operatorname{Fil}^N_r V) \subset \operatorname{Fil}^N_{r-2} V\) and \(N^r : \operatorname{gr}^N_r V \xrightarrow{\sim} \operatorname{gr}^N_{-r} V\) for all \(r \ge 0\) (\cite[{Definition/Proposition 9.2, p. 307}]{Sch12}). \textbf{Deligne\textquotesingle s \(\ell\)-adic weight-monodromy conjecture} asserts that for every \(r \in \mathbb{Z}\) and every lift \(\Phi \in G_k\) of geometric Frobenius, all eigenvalues of \(\Phi\) on \(\operatorname{gr}^N_r V\) are Weil \(q\)-numbers of weight \(i + r\), i.e., algebraic numbers \(\alpha\) satisfying \(|\iota(\alpha)| = q^{(i+r)/2}\) for every embedding \(\iota : \overline{\mathbb{Q}} \hookrightarrow \mathbb{C}\).

In equal characteristic \(p\), Deligne \cite[{Th\'eor\`eme 1.8.4}]{Del80} proved the conjecture for varieties arising from smooth proper families over curves over \(\mathbb{F}_q\) (extended to arbitrary equal-characteristic local fields by Ito \cite{Ito05}). In mixed characteristic, beyond curves, abelian varieties, surfaces (via \cite{RZ82} and de Jong\textquotesingle s alterations \cite{dJ96}), and \(p\)-adically uniformized or Shimura varieties, the landmark breakthrough was Scholze\textquotesingle s proof \cite[{Theorem 9.6}]{Sch12} for smooth set-theoretic complete intersections in smooth projective toric varieties, using perfectoid spaces to tilt to equal characteristic (later adapted to \(p\)-adic realizations for scheme-theoretic complete intersections in \cite{BKV25}, and to complete intersections in abelian varieties via multiplication-by-\(p\) towers in \cite{Wea23}).

Scholze\textquotesingle s method relies fundamentally on the existence of a finite surjective Frobenius-lifting endomorphism \(\varphi : W \to W\) of the ambient variety. By the endomorphism rigidity of rational homogeneous spaces (initiated for Picard rank one by Paranjape--Srinivas \cite{PS89}), a homogeneous space \(G/P\) containing a non-projective-space simple factor admits no finite surjective endomorphism that is non-isomorphic on every factor, and in particular no Frobenius-lifting endomorphism. Consequently, complete intersections in Grassmannians, symplectic and orthogonal Grassmannians, and general classical flag varieties---as well as Fano varieties of linear subspaces on complete intersections, Gushel--Mukai varieties, and Debarre--Voisin fourfolds---have remained outside the reach of perfectoid toric methods.

\subsection{Main results}

We resolve this obstruction for all classical flag varieties and all homogeneous polynomial Schur-functor bundle zero loci on products of Grassmannians and toric varieties.

\begin{stmt}{Theorem A}[Complete intersections in classical flag varieties]
Let \(k\) be a \(p\)-adic local field and let \(\ell \neq p\) be a prime. Let \(G\) be a connected reductive algebraic group over \(k\) whose geometric simple factors are all of classical types \(A_n, B_n, C_n, D_n\), let \(P \subset G\) be a parabolic subgroup over \(k\), and let \(T = \prod_{a=1}^u T_a\) (\(u \ge 0\)) be a smooth projective toric variety over \(k\) (or any \(k\)-form thereof, with \(\dim T_a \ge 1\) for all \(a\); when \(u = 0\), \(T = \operatorname{Spec} k\)). Let \(\mathcal{L}_1, \dots, \mathcal{L}_c\) (\(c \ge 1\)) be line bundles on \((G/P) \times T\) whose restrictions to every \(T_a\) are ample or trivial, whose restrictions to every simple factor of \(G/P\) are globally generated, such that each \(\mathcal{L}_r\) is nontrivial on at least one factor of \((G/P) \times T\), and such that on every simple factor of type \(D_m\) (\(m \ge 3\)) where \(P\) omits both spinor nodes \(m-1\) and \(m\), the coefficients \((a_r, b_r)\) of \((\omega_{m-1}, \omega_m)\) in \(\mathcal{L}_r\) satisfy either \(a_r \ge b_r\) for all \(r\) or \(a_r \le b_r\) for all \(r\). Then every smooth projective variety \(X \subset (G/P) \times T\) over \(k\) of pure codimension \(c\) that is set-theoretically cut out by hypersurfaces \(H_r \in |\mathcal{L}_r|\) (\(1 \le r \le c\)) satisfies Deligne\textquotesingle s \(\ell\)-adic weight-monodromy conjecture in every cohomological degree.
\end{stmt}

In particular, Theorem A applies unconditionally to every smooth set-theoretic complete intersection of hypersurfaces in \(|\mathcal{L}^{\otimes d_r}|\) (\(d_r \ge 1\)) for any ample polarization \(\mathcal{L}\) on \((G/P) \times T\), since the ratio \(a_r/b_r\) is constant across all \(r\). Theorem A is deduced from the following general theorem, which also allows arbitrary disjoint extraneous components in \(Z(s)_{\mathrm{red}}\).

\begin{stmt}{Theorem B}[Zero loci of polynomial Schur-functor bundles]
Let \(k\) be a \(p\)-adic local field and let \(\ell \neq p\) be a prime. Let \(B\) be a \(k\)-form of a finite product \(\prod_{j=1}^t \operatorname{Gr}(k_j, n_j) \times \prod_{a=1}^u T_a\) of Grassmannians (\(1 \le k_j < n_j\)) and smooth projective toric varieties \(T_a\) of dimensions \(\dim T_a \ge 1\) (\(t, u \ge 0\)), and write \(\mathcal{E}_j \to \operatorname{Gr}(k_j, n_j)\) for the tautological rank-\(k_j\) subbundle over \(\bar k\). Let
\[\mathcal{F} = \bigoplus_{\nu=1}^s \mathcal{F}_\nu, \qquad \mathcal{F}_\nu = \left(\bigboxtimes_{j=1}^t \mathbb{S}_{\lambda^{(\nu,j)}}(\mathcal{E}_j^*)\right) \boxtimes \left(\bigboxtimes_{a=1}^u \mathcal{L}_{\nu,a}\right)\]
be a vector bundle over \(k\) such that for each \(\nu \in \{1, \dots, s\}\), each \(\lambda^{(\nu,j)} = (\lambda^{(\nu,j)}_1 \ge \cdots \ge \lambda^{(\nu,j)}_{k_j} \ge 0)\) is a partition of length at most \(k_j\), each \(\mathcal{L}_{\nu,a}\) is ample or trivial on \(T_a\), and either \(\sum_{j=1}^t |\lambda^{(\nu,j)}| \ge 1\) or at least one \(\mathcal{L}_{\nu,a}\) is ample. Let \(s \in H^0(B, \mathcal{F})\) be a global section, and let \(X \subset B\) be any union of connected components of \(Z(s)_{\mathrm{red}}\) that is smooth over \(k\) of pure codimension \(R := \operatorname{rank}(\mathcal{F})\) in \(B\) (with the complementary union \(X' := Z(s)_{\mathrm{red}} \setminus X\) allowed to be arbitrary, possibly singular or of excess dimension; in particular, this holds for any smooth zero locus \(X = Z(s)\) of a regular global section \(s \in H^0(B, \mathcal{F})\)). Then Deligne\textquotesingle s \(\ell\)-adic weight-monodromy conjecture holds for \(H^i(X_{\bar k}, \overline{\mathbb{Q}}_\ell)\) for every \(i \ge 0\).
\end{stmt}

\begin{stmt}{Corollary C}[Iconic geometric families]
Over any \(p\)-adic local field \(k\) and for any prime \(\ell \neq p\), Deligne\textquotesingle s \(\ell\)-adic weight-monodromy conjecture holds in every cohomological degree for:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  every smooth set-theoretic complete intersection of hypersurfaces in \(|\mathcal{L}^{\otimes d_r}|\) (\(d_r \ge 1\)) for any ample polarization \(\mathcal{L}\) on any Grassmannian \(\operatorname{Gr}(d, n)\), symplectic (isotropic or Lagrangian) Grassmannian \(\operatorname{IGr}(d, 2n)\), orthogonal (or spinor) Grassmannian \(\operatorname{OGr}(d, n)\), or arbitrary partial or full classical flag variety \(G/P\) (and more generally any smooth set-theoretic complete intersection satisfying the hypothesis of Theorem A);
\item
  every smooth Fano variety \(F_{d-1}(Z) \subset \operatorname{Gr}(d, n)\) of \((d-1)\)-planes contained in a complete intersection \(Z \subset \mathbb{P}^{n-1}\) of hypersurfaces of degrees \(d_1, \dots, d_r \ge 1\), of expected codimension \(\sum_{i=1}^r \binom{d_i + d - 1}{d - 1}\) in \(\operatorname{Gr}(d, n)\);
\item
  every smooth Gushel--Mukai variety (both ordinary, \(2 \le \dim X \le 5\), and special, \(2 \le \dim X \le 6\), in the classification of \cite{DK18}) and every smooth Debarre--Voisin fourfold (\cite{DV10}, zero locus of a \(3\)-form in \(H^0(\operatorname{Gr}(6, 10), \bigwedge^3 \mathcal{E}^*)\) of codimension \(20\)).
\end{enumerate}
\end{stmt}

\subsection{Strategy of proof}

The key geometric idea is to pull \(X \subset B = \prod_{j=1}^t \operatorname{Gr}(k_j, n_j) \times T\) back along the dominant rational Stiefel--Pl\"ucker frame map from the smooth projective toric variety \(W = \prod_{j=1}^t (\mathbb{P}^{n_j - 1})^{k_j} \times T\) to \(B\). On \(W\), the dual tautological bundle \(\mathcal{E}_j^*\) splits generically into \(\bigoplus_{b=1}^{k_j} \mathcal{O}_{j,b}(1)\), so every polynomial Schur functor \(\mathbb{S}_\lambda(\mathcal{E}_j^*)\) pulls back to a direct sum of toric line bundles, and \(s\) pulls back to \(R = \operatorname{rank}(\mathcal{F})\) sections \(s_1, \dots, s_R\) cutting out a \textbf{singular, possibly excess-dimensional} closed subscheme \(\overline{X} \subset W\).

Three new obstacles arise that are absent from Scholze\textquotesingle s smooth complete-intersection case \cite[{Theorem 9.6}]{Sch12}:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{Singularities, excess intersection along the degeneracy locus \(D \subset W\), and extraneous components \(X'\).} When \(R\) exceeds the codimension of the rank-deficiency locus \(D\) (or when \(Z(s)_{\mathrm{red}}\) contains extra components \(X'\)), \(\overline{X}\) acquires excess components, so \(H^{2 d_{\widehat{X}}}(\overline{X})\) is no longer \(1\)-dimensional and \cite[{Lemma 9.9}]{Sch12} does not apply. We pass to the smooth \(\Sigma\)-equivariant projective-bundle resolution \(\mu : \widetilde{W} = \prod_{j=1}^t \mathbb{P}(\mathcal{E}_j)^{k_j} \times T \to W\) (\(\Sigma = \prod_{j=1}^t S_{k_j}\)). A pigeonhole vanishing argument on degenerate strata (Proposition 3.2) proves that the alternating sign eigenspace \(H^*(-, \mathbb{Q}_\ell)^\chi\) vanishes identically on all boundary and excess loci \(\overline{X}_D\), \(E\), \(E'\), and \(Z_E\), while isolating \(H^*(X, \mathbb{Q}_\ell)\) as a direct summand inside \(H^*(\overline{X}, \mathbb{Q}_\ell)^\chi\) via the Vandermonde class \(\Delta = \prod_j \Delta_{k_j}\), whose Gysin self-intersection along \(\pi_B : \widehat{X} \to X\) is \(\prod_j (-1)^{k_j(k_j-1)/2} k_j! \neq 0\), independently of the Chern classes of \(\mathcal{E}_j\) (Proposition 3.3). Extending classes from \(\widehat{X}\) by zero on \(\widehat{X}'\) ensures they restrict to zero on \(Z_{\mathrm{bad}} := Z_E \cup \widehat{X}'\).
\item
  \textbf{Comparing cup products across the tilt in the presence of excess components.} We pair \(a \cup b \in H^{2 d_{\widehat{X}}}(\overline{X}_C, \mathbb{Q}_\ell(d_{\widehat{X}}))\) (which is \(\Sigma\)-invariant as the product of two \(\chi\)-alternating classes) with the localized Chern cup product \(\gamma = \prod_{r=1}^R c_1^{Z_1^{(r)}}(\mathcal{M}_r, s_r)\) on an open Huber neighborhood \(\widetilde{U}\) of \(\overline{X}_K^{\mathrm{ad}}\) (\cite[{Theorem 3.6(a)}]{Hub98}, which requires no smoothness of \(\overline{X}\)). A three-step Kummer invariance argument (Proposition 5.4) tilts \(\gamma\) to the cycle class \([Y_{C^\flat}]\) of a \textbf{smooth} complete intersection \(Y \subset W_{F_\rho}\) over a global function field \(F_\rho = \mathbb{F}_q(t^{1/p^\rho})\), constructed via a self-contained characteristic-\(p\) multidegree Bertini theorem (Theorem 4.1). Pulling \(\gamma^{\mathrm{alg}}\) back to \(\widetilde{W}_C\), every excess support class on \(Z_{\mathrm{bad}}\) is annihilated by \(\mu^*(a)|_{Z_{\mathrm{bad}}} = 0\), leaving the nonzero Vandermonde pairing on \(\widehat{X}_C\) and proving injectivity of \(\alpha_i : H^i(X_C, \mathbb{Q}_\ell)(-\delta) \hookrightarrow H^{i+2\delta}(Y_{C^\flat}, \mathbb{Q}_\ell)\) (Theorem 6.1).
\item
  \textbf{Transferring weight-monodromy to a subrepresentation.} Unlike a direct summand, an arbitrary subrepresentation of a representation satisfying weight-monodromy need not satisfy weight-monodromy. However, Poincar\'e duality (\cite[{Arcata, VI, Th\'eor\`eme 3.1}]{SGA4h}) and Hard Lefschetz (\cite[{Th\'eor\`eme 4.1.1}]{Del80}) force \(V = H^i(X_C, \overline{\mathbb{Q}}_\ell)(-\delta)\) to be self-dual up to twist \((i + 2\delta)\), so \(N^r|_{V_{w_0 + r}} : V_{w_0 + r} \to V_{w_0 - r}\) is an injection between spaces of equal dimension, hence an isomorphism, and uniqueness of the monodromy filtration concludes the proof (Lemma 2.1).
\end{enumerate}

To deduce Theorem A from Theorem B, we realize every partial and full classical flag variety \(G/P\) scheme-theoretically as a connected component of the zero locus of a regular section of a bilinear-orthogonality and \(\bigwedge^2 \mathcal{E}^* / \operatorname{Sym}^2 \mathcal{E}^*\) bundle inside a product of Grassmannians (\S{}7.1--7.2); allowing arbitrary extraneous components \(X'\) in Theorem B eliminates any need to control the complementary spinor component in type \(D_m\). Finally, for special smooth Gushel--Mukai varieties (double covers of linear sections of \(\operatorname{Gr}(2, 5)\) branched along quadrics, including all GM sixfolds), we apply the same method on the smooth projective toric \(\mathbb{P}^1\)-bundle \(W' = \operatorname{Proj}_{\mathbb{P}^4 \times \mathbb{P}^4} \operatorname{Sym}^\bullet(\mathcal{O}(1,1) \oplus \mathcal{O})\) equipped with the \textbf{anti-symmetric} \(S_2\)-linearization on \(\mathcal{O}(1, 1)\) (Proposition 7.2).

\section{Weight-monodromy for weight-symmetric subrepresentations}

We state our subrepresentation criterion abstractly so that it applies directly over both mixed-characteristic and equal-characteristic Galois groups (including perfectoid fields \(K\) and finite extensions thereof).

\begin{stmt}{Lemma 2.1}
Let \(q > 1\) be a power of \(p\), let \(\ell \neq p\), let \(G\) be a group, and let \(W\) be a finite-dimensional \(\overline{\mathbb{Q}}_\ell\)-representation of \(G\) equipped with an element \(\Phi \in G\) and a nilpotent endomorphism \(N \in \operatorname{End}(W)\) satisfying \(N \Phi = q \Phi N\). Assume that \(W\) satisfies weight-monodromy centered at an integer \(w_0\): for every \(r \in \mathbb{Z}\), all eigenvalues of \(\Phi\) on \(\operatorname{gr}^N_r W\) are Weil \(q\)-numbers of weight \(w_0 + r\). Let \(V \subset W\) be a \((\Phi, N)\)-invariant subspace whose \(\Phi\)-eigenvalues are weight-symmetric around \(w_0\), meaning \(\dim V_{w_0 + r} = \dim V_{w_0 - r}\) for all \(r \ge 0\) (where \(V_w\) is the direct sum of generalized \(\Phi\)-eigenspaces of Weil weight \(w\)). Then \(V\) satisfies weight-monodromy centered at \(w_0\): for every \(r \in \mathbb{Z}\), all eigenvalues of \(\Phi\) on \(\operatorname{gr}^N_r V\) are Weil \(q\)-numbers of weight \(w_0 + r\).
\end{stmt}

\begin{proof}
Because \(\operatorname{Fil}^N_\bullet W\) is separated and exhaustive and each \(\operatorname{gr}^N_r W\) has all \(\Phi\)-eigenvalues of integer Weil weight \(w_0 + r\), \(W\) decomposes uniquely as \(W = \bigoplus_{w \in \mathbb{Z}} W_w\), where \(W_w\) is the direct sum of all generalized \(\Phi\)-eigenspaces whose eigenvalues are Weil \(q\)-numbers of weight \(w\). From \(\Phi N = q^{-1} N \Phi\) and \(|q^{-1}| = q^{-2/2}\), we have \(N(W_w) \subset W_{w - 2}\).

Since \(\operatorname{Fil}^N_r W\) is \(\Phi\)-stable, \(\operatorname{Fil}^N_r W = \bigoplus_w (\operatorname{Fil}^N_r W \cap W_w)\), so purity of \(\operatorname{gr}^N_r W\) in weight \(w_0 + r\) forces \(\operatorname{Fil}^N_r W \cap W_w = \operatorname{Fil}^N_{r-1} W \cap W_w\) whenever \(w \neq w_0 + r\). By separatedness and exhaustiveness of \(\operatorname{Fil}^N_\bullet W\), induction on \(r\) yields
\[\operatorname{Fil}^N_r W = \bigoplus_{w \le w_0 + r} W_w \qquad (r \in \mathbb{Z}).\]
Thus \(\operatorname{gr}^N_r W \cong W_{w_0 + r}\) canonically, and the defining isomorphism \(N^r : \operatorname{gr}^N_r W \xrightarrow{\sim} \operatorname{gr}^N_{-r} W\) says precisely that \(N^r : W_{w_0 + r} \xrightarrow{\sim} W_{w_0 - r}\) is an isomorphism for every \(r \ge 0\).

Now \(V \subset W\) is \(\Phi\)- and \(N\)-stable, so \(V = \bigoplus_{w \in \mathbb{Z}} V_w\) with \(V_w = V \cap W_w\) and \(N(V_w) \subset V_{w-2}\). For every \(r \ge 0\), the restriction \(N^r|_{V_{w_0 + r}} : V_{w_0 + r} \to V_{w_0 - r}\) is the restriction of the injective map \(N^r : W_{w_0 + r} \xrightarrow{\sim} W_{w_0 - r}\), hence is injective. Since \(\dim V_{w_0 + r} = \dim V_{w_0 - r}\) by hypothesis, \(N^r : V_{w_0 + r} \xrightarrow{\sim} V_{w_0 - r}\) is an isomorphism for every \(r \ge 0\). Defining \(F_r V := \bigoplus_{w \le w_0 + r} V_w\) yields a separated, exhaustive, increasing filtration with \(N(F_r V) \subset F_{r-2} V\) and \(N^r : \operatorname{gr}^F_r V = V_{w_0 + r} \xrightarrow{\sim} V_{w_0 - r} = \operatorname{gr}^F_{-r} V\) for all \(r \ge 0\). By uniqueness of the monodromy filtration (\cite[{Definition/Proposition 9.2}]{Sch12}), \(F_r V = \operatorname{Fil}^N_r V\) for all \(r\), so \(\operatorname{gr}^N_r V = V_{w_0 + r}\) is pure of weight \(w_0 + r\).
\end{proof}

\begin{stmt}{Corollary 2.2}
Let \(X\) be a smooth projective variety of pure dimension \(d_X\) over a \(p\)-adic local field \(k\), \(\ell \neq p\), \(i \ge 0\), and \(\delta \ge 0\). Then \(V := H^i(X_{\bar k}, \overline{\mathbb{Q}}_\ell)(-\delta)\) satisfies \(V^\vee \cong V(i + 2\delta)\) as \(G_k\)-representations. Consequently, for any finite extension \(k'/k\) with residue cardinality \(q'\) and any lift \(\Phi \in G_{k'}\) of geometric Frobenius whose eigenvalues on \(V\) are Weil \(q'\)-numbers of integer weights, we have \(\dim V_{w_0 + r} = \dim V_{w_0 - r}\) for \(w_0 = i + 2\delta\) and every \(r \ge 0\).
\end{stmt}

\begin{proof}
Let \(\eta = c_1(\mathcal{O}_X(1)) \in H^2(X_{\bar k}, \mathbb{Q}_\ell(1))^{G_k}\) for an ample line bundle \(\mathcal{O}_X(1)\) on \(X/k\). By Poincar\'e duality in arbitrary dimension (\cite[{Arcata, VI, Th\'eor\`eme 3.1, p. 71}]{SGA4h}), whose trace morphism \(\operatorname{Tr} : H^{2 d_X}(X_{\bar k}, \mathbb{Q}_\ell(d_X)) \to \mathbb{Q}_\ell\) is canonical and hence \(G_k\)-equivariant, we have a \(G_k\)-equivariant isomorphism \(H^i(X_{\bar k}, \overline{\mathbb{Q}}_\ell)^\vee \cong H^{2 d_X - i}(X_{\bar k}, \overline{\mathbb{Q}}_\ell)(d_X)\). By the Hard Lefschetz theorem in characteristic \(0\) (deduced from \cite[{Th\'eor\`eme 4.1.1, p. 217}]{Del80} by spreading \((X, \mathcal{O}_X(1))\) out to a smooth projective family over a finitely generated \(\mathbb{Z}\)-subalgebra of \(k\) and applying smooth and proper base change to a closed fiber of positive characteristic \(\neq \ell\), or equivalently via comparison with singular cohomology over \(\mathbb{C}\)), applying the inverse \((\cup \eta^{d_X - i})^{-1}\) of cupping with \(\eta^{d_X - i}\) for \(i \le d_X\) (and cupping with \(\eta^{i - d_X}\) for \(i > d_X\)) gives a \(G_k\)-equivariant isomorphism \(H^{2 d_X - i}(X_{\bar k}, \overline{\mathbb{Q}}_\ell)(d_X) \cong H^i(X_{\bar k}, \overline{\mathbb{Q}}_\ell)(i)\). Combining the two and twisting by \((-\delta)\) gives \(V^\vee = H^i(X_{\bar k}, \overline{\mathbb{Q}}_\ell)^\vee(\delta) \cong H^i(X_{\bar k}, \overline{\mathbb{Q}}_\ell)(i + \delta) = V(w_0)\) with \(w_0 = i + 2\delta\). If \(\alpha\) is a \(\Phi\)-eigenvalue on \(V\) of weight \(w_0 + r\), then \(\alpha^{-1}\) is a \(\Phi\)-eigenvalue on \(V^\vee\) of weight \(-(w_0 + r)\); since geometric Frobenius acts on \(\mathbb{Q}_\ell(w_0)\) by \((q')^{-w_0}\) (shifting weights by \(-2w_0\)), the isomorphism \(V^\vee \cong V(w_0)\) pairs weight \(-(w_0 + r)\) with weight \(w' - 2w_0\), giving \(w' = w_0 - r\) with equal algebraic multiplicity.
\end{proof}

\section{Stiefel--Pl\"ucker resolution, pigeonhole vanishing, and Vandermonde self-intersection}

In this section we work over an algebraically closed field \(C\) of characteristic \(0\) (later \(C = \overline{K}^\wedge\)). Let
\[B = \prod_{j=1}^t \operatorname{Gr}(k_j, V_j) \times T, \qquad T = \prod_{a=1}^u T_a,\]
where \(V_j = C^{n_j}\), \(1 \le k_j < n_j\), and each \(T_a\) is a smooth projective toric variety with \(\dim T_a \ge 1\). Define the smooth projective toric variety
\[W := \prod_{j=1}^t (\mathbb{P}(V_j))^{k_j} \times T, \qquad N := \dim W = \sum_{j=1}^t k_j(n_j - 1) + \dim T.\]
Let \(\Sigma := \prod_{j=1}^t S_{k_j}\) act on \(W\) by permuting the \(k_j\) factors of \((\mathbb{P}(V_j))^{k_j}\) and trivially on \(T\), with product sign character \(\chi := \operatorname{sgn}_1 \boxtimes \cdots \boxtimes \operatorname{sgn}_t : \Sigma \to \{\pm 1\}\). Let \(D_j \subset (\mathbb{P}(V_j))^{k_j}\) be the closed degeneracy locus of tuples \((L_1, \dots, L_{k_j})\) with \(\dim \operatorname{span}(L_1, \dots, L_{k_j}) < k_j\), and set \(D := \bigcup_{j=1}^t \mathrm{pr}_j^{-1}(D_j) \subset W\) (note \(D = \emptyset\) if \(t = 0\) or all \(k_j = 1\)). On \(W \setminus D\), taking spans defines a \(\Sigma\)-invariant smooth surjective morphism \(\psi_0 : W \setminus D \to B\).

Let \(\mathcal{E}_j \to \operatorname{Gr}(k_j, V_j)\) be the tautological rank-\(k_j\) subbundle, and define
\[\widetilde{W} := \prod_{j=1}^t \mathbb{P}(\mathcal{E}_j)^{k_j} \times T, \qquad \delta := \frac{1}{2} \sum_{j=1}^t k_j(k_j - 1) \in \mathbb{Z}_{\ge 0}.\]
Then \(\widetilde{W}\) is smooth and projective of dimension \(N\), the bundle projection \(\pi_B : \widetilde{W} \to B\) has fiber \(\prod_{j=1}^t (\mathbb{P}^{k_j - 1})^{k_j}\) of relative dimension \(2\delta\), and the forgetful morphism \(\mu : \widetilde{W} \to W\) is \(\Sigma\)-equivariant and restricts to an isomorphism \(\widetilde{W} \setminus E_{\widetilde{W}} \xrightarrow{\sim} W \setminus D\), where \(E_{\widetilde{W}} := \mu^{-1}(D)\).

\subsection{Pullback of polynomial Schur-functor sections}

Let \(\mathcal{F} = \bigoplus_{\nu=1}^s \mathcal{F}_\nu\) be as in Theorem B, with \(R := \operatorname{rank}(\mathcal{F})\). On \(W\), set \(\mathcal{U}_j := \bigoplus_{b=1}^{k_j} \mathcal{O}_{j,b}(-1)\). Dualizing the canonical bundle map \(\phi_j : \mathcal{U}_j \to V_j \otimes \mathcal{O}_W\) and applying \(\mathbb{S}_\lambda\) yields a \(\Sigma\)-equivariant map
\[\mathbb{S}_\lambda(\phi_j^*) : \mathbb{S}_\lambda(V_j^*) \otimes \mathcal{O}_W \longrightarrow \mathbb{S}_\lambda(\mathcal{U}_j^*) \;\cong\; \bigoplus_{\tau \in \mathrm{SSYT}(\lambda, k_j)} \mathcal{O}_j(\operatorname{wt}(\tau)),\]
where \(\mathrm{SSYT}(\lambda, k_j)\) indexes a \(\mathbb{G}_m^{k_j}\)-weight basis of \(\mathbb{S}_\lambda(C^{k_j})\) with weights \(\operatorname{wt}(\tau) \in \mathbb{Z}_{\ge 0}^{k_j}\) of total degree \(|\lambda|\). By the Borel--Weil theorem (\(H^0(\operatorname{Gr}(k_j, V_j), \mathbb{S}_\lambda(\mathcal{E}_j^*)) = \mathbb{S}_\lambda(V_j^*)\)) and K\"unneth, any global section \(s \in H^0(B, \mathcal{F})\) pulls back to a \(\Sigma\)-equivariant global section \(\bar s = (s_1, \dots, s_R)\) of the split toric vector bundle
\[\overline{\mathcal{F}} = \bigoplus_{\nu=1}^s \left(\bigboxtimes_{j=1}^t \mathbb{S}_{\lambda^{(\nu,j)}}(\mathcal{U}_j^*)\right) \boxtimes \left(\bigboxtimes_{a=1}^u \mathcal{L}_{\nu,a}\right) \;\cong\; \bigoplus_{r=1}^R \mathcal{M}_r,\]
where each toric line bundle \(\mathcal{M}_r = \big(\bigboxtimes_{j=1}^t \mathcal{O}_j(\alpha^{(r,j)})\big) \boxtimes \big(\bigboxtimes_{a=1}^u \mathcal{L}_{r,a}\big)\) has \(\alpha^{(r,j)} \in \mathbb{Z}_{\ge 0}^{k_j}\), each \(\mathcal{L}_{r,a}\) ample or trivial on \(T_a\), and at least one factor ample.

Now write \(Z(s)_{\mathrm{red}} = X \sqcup X' \subset B\) as in Theorem B, where \(X\) is a union of connected components of \(Z(s)_{\mathrm{red}}\) smooth of pure codimension \(R\) in \(B\), and \(X' := Z(s)_{\mathrm{red}} \setminus X\) is the complementary disjoint closed subscheme (possibly empty, singular, or of excess dimension). If \(X = \emptyset\), Theorem B is vacuous; assume henceforth \(X \neq \emptyset\). Set
\[\overline{X} := \{s_1 = \cdots = s_R = 0\} \subset W, \qquad \widehat{X} := \pi_B^{-1}(X), \qquad \widehat{X}' := \pi_B^{-1}(X'), \qquad Z := \mu^{-1}(\overline{X}) \subset \widetilde{W},\]
and write \(\overline{X}_D := \overline{X} \cap D\), \(E := \widehat{X} \cap E_{\widetilde{W}}\), \(E' := \widehat{X}' \cap E_{\widetilde{W}}\), and \(Z_E := Z \cap E_{\widetilde{W}} = \mu^{-1}(\overline{X}_D)\). Note that \(\widehat{X}\) and \(\widehat{X}'\) are disjoint closed subschemes of \(\widetilde{W}\), and \(Z_{\mathrm{red}} = \widehat{X} \cup \widehat{X}' \cup (Z_E)_{\mathrm{red}}\).

\begin{stmt}{Lemma 3.1}
\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  Over \(W \setminus D\), \(\phi_j\) induces an isomorphism \(\mathcal{U}_j|_{W \setminus D} \xrightarrow{\sim} \psi_0^* \mathcal{E}_j\), so \(\mu\) restricts to an isomorphism \((\widehat{X} \setminus E) \sqcup (\widehat{X}' \setminus E') \xrightarrow{\sim} (\overline{X} \setminus D)_{\mathrm{red}}\). In particular, on \(\widetilde{W} \setminus (Z_E \cup \widehat{X}')\), the \(R\) Cartier divisors \(\{\mu^*(s_r) = 0\}\) intersect set-theoretically in the smooth closed subvariety \(\widehat{X} \setminus E\) of pure codimension \(R\).
\item
  \(\overline{X}\) is \(\Sigma\)-invariant. For any \(x = ((L^{(j)}_b), y) \in W(C)\) with \(W^{(j)}_x := \operatorname{span}(L^{(j)}_1, \dots, L^{(j)}_{k_j})\) of dimension \(r_j \in \{1, \dots, k_j\}\), we have \(x \in \overline{X}(C)\) if and only if the restriction of \(s\) to \(\bigoplus_\nu (\bigotimes_j \mathbb{S}_{\lambda^{(\nu,j)}}((W^{(j)}_x)^*)) \otimes \bigotimes_a (\mathcal{L}_{\nu,a})_y\) vanishes.
\end{enumerate}
\end{stmt}

\begin{proof}
Part (1) follows immediately from \(\mathcal{U}_j|_{W \setminus D} \xrightarrow{\sim} \psi_0^* \mathcal{E}_j\) and the disjointness of \(\widehat{X}\) and \(\widehat{X}'\). For (2), the surjection \(\bigoplus_{b=1}^{k_j} L^{(j)}_b \twoheadrightarrow W^{(j)}_x\) admits a linear splitting over the field \(C\), so its dual \((W^{(j)}_x)^* \hookrightarrow \bigoplus_{b=1}^{k_j} (L^{(j)}_b)^*\) is a split injection. Every functor (in particular \(\mathbb{S}_\lambda\)) preserves split injections, and taking tensor products over \(j\) and with the \(1\)-dimensional lines \((\mathcal{L}_{\nu,a})_y\) preserves injectivity. Thus \(\bar s(x) = 0\) if and only if \(s|_{(W^{(1)}_x, \dots, W^{(t)}_x, y)} = 0\). (If \(r_j < \ell(\lambda^{(\nu,j)})\), then \(\mathbb{S}_{\lambda^{(\nu,j)}}((W^{(j)}_x)^*) = 0\) and the \(\nu\)-th condition holds vacuously.) Since permuting \((L^{(j)}_1, \dots, L^{(j)}_{k_j})\) leaves \(W^{(j)}_x\) unchanged, \(\overline{X}\) is \(\Sigma\)-invariant.
\end{proof}

\subsection{Pigeonhole vanishing on degenerate strata}

Since \(\mathbb{Q}_\ell\) has characteristic \(0\), taking the \(\chi\)-isotypic component \(M^\chi := e_\chi M\) (with \(e_\chi = |\Sigma|^{-1} \sum_{\sigma \in \Sigma} \chi(\sigma) \sigma\)) is an exact functor on \(\mathbb{Q}_\ell[\Sigma]\)-modules. By topological (nilpotent) invariance of \'etale cohomology, \(H^*(Y, \mathbb{Q}_\ell) = H^*(Y_{\mathrm{red}}, \mathbb{Q}_\ell)\) for every scheme \(Y\), so we may evaluate cohomology on reduced induced structures throughout.

\begin{stmt}{Proposition 3.2}[Pigeonhole vanishing]
We have
\[H^*(\overline{X}_D, \mathbb{Q}_\ell)^\chi = 0, \qquad H^*(E, \mathbb{Q}_\ell)^\chi = 0, \qquad H^*(E', \mathbb{Q}_\ell)^\chi = 0, \qquad H^*(Z_E, \mathbb{Q}_\ell)^\chi = 0.\]
\end{stmt}

\begin{proof}
If \(t = 0\) or \(k_j = 1\) for all \(j\), then \(D = \emptyset\), so all four spaces are empty and the claim is vacuous. Otherwise, we prove by induction on \(|\underline{r}| := \sum_{j=1}^t r_j\) the following general claim: for any rank tuple \(\underline{r} = (r_1, \dots, r_t)\) with \(1 \le r_j \le k_j\) for all \(j\) and \(r_{j_0} < k_{j_0}\) for at least one \(j_0\), and any reduced finite-type \(C\)-scheme \(S\) with trivial \(\Sigma\)-action equipped with a morphism \(S \to \prod_{j=1}^t \operatorname{Gr}(r_j, V_j)\), let \(P(S) := \prod_{j=1}^t \mathbb{P}(\mathcal{E}_{j, r_j}|_S)^{k_j}\) (fiber product taken over \(S\), with \(\Sigma\) permuting the \(k_j\) factors) and let \(U(S) \subset P(S)\) be the open \(\Sigma\)-invariant locus where for every \(j\) the \(k_j\) lines in \(\mathcal{E}_{j, r_j}\) span \(\mathcal{E}_{j, r_j}\). Then \(H^*_c(U(S), \mathbb{Q}_\ell)^\chi = 0\).

\begin{itemize}
\item
  \emph{Base case (\(r_1 = \cdots = r_t = 1\), with some \(k_{j_0} \ge 2\)):} Then \(U(S) = P(S) = S\) has trivial \(\Sigma\)-action while \(\chi \neq 1\), so \(H^*_c(U(S), \mathbb{Q}_\ell)^\chi = 0\).
\item
  \emph{Inductive step:} For the proper smooth projective bundle \(\theta : P(S) \to S\), we have \(R\theta_! \mathbb{Q}_\ell = R\theta_* \mathbb{Q}_\ell\), so the projective bundle formula in compactly supported cohomology gives \(H^*_c(P(S), \mathbb{Q}_\ell)\) as a direct sum of shifted copies of \(H^*_c(S, \mathbb{Q}_\ell)\) indexed by the monomials \(\prod_{j=1}^t \prod_{b=1}^{k_j} \xi_{j,b}^{a_{j,b}}\) (\(0 \le a_{j,b} \le r_j - 1\)), where \(\Sigma\) acts trivially on \(H^*_c(S, \mathbb{Q}_\ell)\) and permutes \(\xi_{j,1}, \dots, \xi_{j,k_j}\), hence permutes the summands. Since \(r_{j_0} < k_{j_0}\), by the pigeonhole principle, every tuple \((a_{j_0, 1}, \dots, a_{j_0, k_{j_0}}) \in \{0, \dots, r_{j_0} - 1\}^{k_{j_0}}\) has two equal entries \(a_{j_0, b} = a_{j_0, b'}\) (\(b \neq b'\)). The transposition \((b, b') \in S_{k_{j_0}} \le \Sigma\) fixes that monomial, hence acts as the identity on its summand, while satisfying \(\chi((b, b')) = -1\), so \(e_\chi\) annihilates every summand and \(H^*_c(P(S), \mathbb{Q}_\ell)^\chi = 0\).

  Stratify the closed complement \(P(S) \setminus U(S)\) by the strictly smaller rank tuples \(\underline{r}' < \underline{r}\) (\(r'_j = \dim \operatorname{span}(L^{(j)}_1, \dots, L^{(j)}_{k_j}) \le r_j\), with \(|\underline{r}'| < |\underline{r}|\) and still \(r'_{j_0} \le r_{j_0} < k_{j_0}\)). On the reduced \(\underline{r}'\)-stratum, recording the spanned subspaces \(W'^{(j)} \subset \mathcal{E}_{j, r_j}\) identifies the stratum \(\Sigma\)-equivariantly with \(U(S_{\underline{r}'})\) over the \(\Sigma\)-trivial base \(S_{\underline{r}'} := \prod_{j=1}^t \operatorname{Gr}(r'_j, \mathcal{E}_{j, r_j}|_S)\) (fiber product over \(S\)). By the inductive hypothesis, \(H^*_c(U(S_{\underline{r}'}), \mathbb{Q}_\ell)^\chi = 0\) for every \(\underline{r}' < \underline{r}\), so \(H^*_c(P(S) \setminus U(S), \mathbb{Q}_\ell)^\chi = 0\). The localization sequence
  \[0 = H^{*-1}_c(P(S) \setminus U(S), \mathbb{Q}_\ell)^\chi \longrightarrow H^*_c(U(S), \mathbb{Q}_\ell)^\chi \longrightarrow H^*_c(P(S), \mathbb{Q}_\ell)^\chi = 0\]
  yields \(H^*_c(U(S), \mathbb{Q}_\ell)^\chi = 0\).
\end{itemize}

Finally, stratify the reduced subschemes of the proper schemes \(\overline{X}_D\), \(E\), \(E'\), and \(Z_E\) by the rank tuple \(\underline{r}\) of the spanned subspaces \(W^{(j)}_x\) (where at least one \(j_0\) satisfies \(r_{j_0} < k_{j_0}\)). By Lemma 3.1(2), the reduced \(\underline{r}\)-stratum is \(\Sigma\)-equivariantly isomorphic to \(U(S_{\underline{r}})\) over the \(\Sigma\)-trivial reduced base:

\begin{itemize}
\tightlist
\item
  \(S_{\underline{r}} = B_{\underline{r}} := \{((W^{(j)}), y) \in \prod_j \operatorname{Gr}(r_j, V_j) \times T : s|_{((W^{(j)}), y)} = 0\}_{\mathrm{red}}\) for \(\overline{X}_D\);
\item
  \(S_{\underline{r}} = \{((V^{(j)}), (W^{(j)}), y) : ((V^{(j)}), y) \in X, \, W^{(j)} \subset V^{(j)}\}_{\mathrm{red}}\) for \(E\);
\item
  \(S_{\underline{r}} = \{((V^{(j)}), (W^{(j)}), y) : ((V^{(j)}), y) \in X', \, W^{(j)} \subset V^{(j)}\}_{\mathrm{red}}\) for \(E'\);
\item
  \(S_{\underline{r}} = \{((V^{(j)}), (W^{(j)}), y) : ((W^{(j)}), y) \in B_{\underline{r}}, \, W^{(j)} \subset V^{(j)}\}_{\mathrm{red}}\) for \(Z_E\).
\end{itemize}

Notice that no smoothness assumption on \(X'\) is used anywhere. Since every reduced stratum has \(H^*_c(-, \mathbb{Q}_\ell)^\chi = 0\), nilpotent invariance and the localization exact sequence yield \(H^*(\overline{X}_D, \mathbb{Q}_\ell)^\chi = H^*(E, \mathbb{Q}_\ell)^\chi = H^*(E', \mathbb{Q}_\ell)^\chi = H^*(Z_E, \mathbb{Q}_\ell)^\chi = 0\).
\end{proof}

\subsection{\texorpdfstring{Vandermonde isolation, zero extension off \texorpdfstring{\(X\)}{X}, and fiber self-intersection}{Vandermonde isolation, zero extension off X, and fiber self-intersection}}

\begin{stmt}{Proposition 3.3}
Let \(\xi_{j,b} := c_1(\mathcal{O}_{j,b}(1)) \in H^2(\widetilde{W}, \mathbb{Q}_\ell(1))\) and define the Vandermonde class
\[\Delta := \prod_{j=1}^t \Delta_{k_j} \;\in\; H^{2\delta}(\widetilde{W}, \mathbb{Q}_\ell(\delta))^\chi, \qquad \Delta_{k_j} := \prod_{1 \le a < b \le k_j} (\xi_{j,a} - \xi_{j,b})\]
(with \(\Delta := 1\) if \(t = 0\) or all \(k_j = 1\)). Set \(Z_{\mathrm{bad}} := Z_E \cup \widehat{X}' \subset Z\). Then:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  For every \(i \ge 0\) and \(n \in \mathbb{Z}\), the map \(a_0 \mapsto \pi_B^*(a_0) \cup \Delta\) is an isomorphism \(H^i(X, \mathbb{Q}_\ell(n)) \xrightarrow{\sim} H^{i + 2\delta}(\widehat{X}, \mathbb{Q}_\ell(n + \delta))^\chi\) (equivalently \(H^i(X, \mathbb{Q}_\ell)(-\delta) \xrightarrow{\sim} H^{i + 2\delta}(\widehat{X}, \mathbb{Q}_\ell)^\chi\) when \(n = -\delta\)).
\item
  The pullback map \(H^*(\overline{X}, \mathbb{Q}_\ell(n))^\chi \xrightarrow{\sim} H^*(\widehat{X}, \mathbb{Q}_\ell(n))^\chi \oplus H^*(\widehat{X}', \mathbb{Q}_\ell(n))^\chi\) induced by \(\mu|_{\widehat{X} \sqcup \widehat{X}'}\) is an isomorphism. Defining \(\Psi_{i, n} : H^i(X, \mathbb{Q}_\ell(n)) \hookrightarrow H^{i + 2\delta}(\overline{X}, \mathbb{Q}_\ell(n + \delta))^\chi\) as the unique lift of \((\pi_B^*(a_0) \cup \Delta, \, 0)\), every class \(a \in \operatorname{im}(\Psi_{i, n})\) satisfies \(\mu^*(a)|_{Z_{\mathrm{bad}}} = 0\) in \(H^{i + 2\delta}(Z_{\mathrm{bad}}, \mathbb{Q}_\ell(n + \delta))\).
\item
  Under the Gysin pushforward \((\pi_B)_* : H^{* + 4\delta}(\widehat{X}, \mathbb{Q}_\ell(2\delta)) \to H^*(X, \mathbb{Q}_\ell)\), we have
  \[(\pi_B)_*(\Delta^2) \;=\; \prod_{j=1}^t \big((-1)^{k_j(k_j - 1)/2} k_j!\big) \;\in\; H^0(X, \mathbb{Q}_\ell) \setminus \{0\}.\]
  Consequently, for any connected component \(X_\alpha\) of \(X\) of dimension \(d_X\) and any \(a_0 \in H^i(X_\alpha, \mathbb{Q}_\ell)\), \(b_0 \in H^{2 d_X - i}(X_\alpha, \mathbb{Q}_\ell(d_X))\),
  \[\int_{\widehat{X}_\alpha} (\pi_B^*(a_0) \cup \Delta) \cup (\pi_B^*(b_0) \cup \Delta) \;=\; \left(\prod_{j=1}^t (-1)^{k_j(k_j - 1)/2} k_j!\right) \int_{X_\alpha} a_0 \cup b_0 \;\in\; \mathbb{Q}_\ell.\]
\end{enumerate}
\end{stmt}

\begin{proof}
\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  By the projective bundle formula for \(\pi_B : \widehat{X} = \prod_{j=1}^t \mathbb{P}(\mathcal{E}_j|_X)^{k_j} \to X\), \(H^*(\widehat{X}, \mathbb{Q}_\ell(n + \delta))\) is a free module over \(H^*(X, \mathbb{Q}_\ell(n))\) (up to degree and twist shifts) with basis \(\prod_{j,b} \xi_{j,b}^{a_{j,b}}\) (\(0 \le a_{j,b} \le k_j - 1\)). A basis monomial survives under \(e_\chi\) if and only if for each \(j\) the exponents \((a_{j,1}, \dots, a_{j,k_j})\) are a permutation of \((0, 1, \dots, k_j - 1)\), forming a single \(\Sigma\)-orbit whose \(\chi\)-antisymmetrization is \(\pm \Delta \in H^{2\delta}(\widehat{X}, \mathbb{Q}_\ell(\delta))^\chi\).
\item
  Because \(\mu\) restricts to an isomorphism \((\widehat{X} \setminus E) \sqcup (\widehat{X}' \setminus E') \xrightarrow{\sim} (\overline{X} \setminus \overline{X}_D)_{\mathrm{red}}\) (Lemma 3.1(1)), nilpotent invariance and the excision sequence for the closed pairs \((\overline{X}_{\mathrm{red}}, (\overline{X}_D)_{\mathrm{red}})\) and \((\widehat{X} \sqcup \widehat{X}', E \sqcup E')\) yield the proper-descent exact sequence
  \[\cdots \to H^{*-1}(E \sqcup E') \to H^*(\overline{X}) \to H^*(\widehat{X}) \oplus H^*(\widehat{X}') \oplus H^*(\overline{X}_D) \to H^*(E \sqcup E') \to \cdots\]
  (with \(\mathbb{Q}_\ell(n)\) coefficients). Applying the exact functor \((-)^\chi\) and Proposition 3.2 (\(H^*(E)^\chi = H^*(E')^\chi = H^*(\overline{X}_D)^\chi = 0\)) yields the isomorphism \(H^*(\overline{X}, \mathbb{Q}_\ell(n))^\chi \xrightarrow{\sim} H^*(\widehat{X}, \mathbb{Q}_\ell(n))^\chi \oplus H^*(\widehat{X}', \mathbb{Q}_\ell(n))^\chi\).
  Applying the Mayer--Vietoris exact sequence to the union of closed subschemes \(Z_{\mathrm{bad}} = Z_E \cup \widehat{X}'\) (whose intersection is \((Z_E \cap \widehat{X}')_{\mathrm{red}} = E'_{\mathrm{red}}\)) and taking \((-)^\chi\) gives
  \[\underbrace{H^{*-1}(E')^\chi}_{=\, 0} \longrightarrow H^*(Z_{\mathrm{bad}})^\chi \longrightarrow \underbrace{H^*(Z_E)^\chi}_{=\, 0} \oplus H^*(\widehat{X}')^\chi \longrightarrow \underbrace{H^*(E')^\chi}_{=\, 0}.\]
  Hence \(H^*(Z_{\mathrm{bad}}, \mathbb{Q}_\ell(n + \delta))^\chi \xrightarrow{\sim} H^*(\widehat{X}', \mathbb{Q}_\ell(n + \delta))^\chi\) is an isomorphism. For \(a = \Psi_{i, n}(a_0) \in H^{i+2\delta}(\overline{X}, \mathbb{Q}_\ell(n + \delta))^\chi\), we have \(\mu^*(a)|_{\widehat{X}'} = 0\) by definition, and therefore \(\mu^*(a)|_{Z_{\mathrm{bad}}} = 0\).
\item
  Since \(\pi_B : \widehat{X} \to X\) is the fiber product over \(X\) of the \(\mathbb{P}^{k_j - 1}\)-bundles \(\pi_{j,b} : \mathbb{P}(\mathcal{E}_j|_X) \to X\), the Gysin pushforward is multiplicative across factors: \((\pi_B)_*(\prod_{j,b} \xi_{j,b}^{m_{j,b}}) = \prod_{j,b} (\pi_{j,b})_*(\xi_{j,b}^{m_{j,b}})\). For each factor, \((\pi_{j,b})_*(\xi_{j,b}^m) = 0\) for \(0 \le m < k_j - 1\) by degree reasons and \((\pi_{j,b})_*(\xi_{j,b}^{k_j - 1}) = 1\). Every monomial \(\prod_{b=1}^{k_j} \xi_{j,b}^{m_{j,b}}\) in \(\Delta_{k_j}^2\) has \(\sum_{b=1}^{k_j} m_{j,b} = k_j(k_j - 1)\); hence if some \(m_{j,b} > k_j - 1\), then another \(m_{j,b'} < k_j - 1\) and the pushforward vanishes identically, independently of the Chern classes of \(\mathcal{E}_j\). The only surviving monomials have \(m_{j,1} = \cdots = m_{j,k_j} = k_j - 1\). Expanding \(\Delta_{k_j} = (-1)^{k_j(k_j - 1)/2} \sum_{\tau \in S_{k_j}} \operatorname{sgn}(\tau) \prod_b \xi_{j,b}^{\tau(b)-1}\) (whose prefactor squares to \(+1\)), each \(\tau \in S_{k_j}\) pairs uniquely with \(\sigma = w_0 \circ \tau\) (where \(w_0(b) = k_j + 1 - b\) has sign \((-1)^{k_j(k_j - 1)/2}\)), yielding \((\pi_{B,j})_*(\Delta_{k_j}^2) = (-1)^{k_j(k_j - 1)/2} k_j!\) for the projection \(\pi_{B,j}\) along the \(k_j\) factors \(\mathbb{P}(\mathcal{E}_j|_X)\) of block \(j\) alone. Multiplying over \(j = 1, \dots, t\) gives \((\pi_B)_*(\Delta^2) = \prod_{j=1}^t (-1)^{k_j(k_j - 1)/2} k_j!\), and applying the projection formula proves (3). \qedhere
\end{enumerate}
\end{proof}

\section{\texorpdfstring{Characteristic-\texorpdfstring{\(p\)}{p} multidegree Bertini smoothness}{Characteristic-p multidegree Bertini smoothness}}

Write \(W = \prod_{v \in \mathcal{I}} M_v\), where \(\mathcal{I}\) indexes the \(\sum_{j=1}^t k_j\) projective spaces \(\mathbb{P}^{n_j - 1}\) and the \(u\) smooth projective toric varieties \(T_1, \dots, T_u\) (all of dimensions \(d_v \ge 1\)). Each line bundle \(\mathcal{M}_r\) (\(1 \le r \le R\)) on \(W\) has the form \(\bigboxtimes_{v \in \mathcal{I}} \mathcal{L}_{r,v}\), where each \(\mathcal{L}_{r,v}\) is ample or trivial on \(M_v\) and the active set \(A(r) := \{v \in \mathcal{I} : \mathcal{L}_{r,v} \text{ is ample}\}\) is nonempty. For \(\kappa \gg 0\), \(\mathcal{N}_{r,v} := \mathcal{L}_{r,v}^{\otimes p^\kappa}\) is very ample on \(M_v\) for every \(v \in A(r)\).

\begin{stmt}{Theorem 4.1}[Multidegree Bertini smoothness in arbitrary characteristic]
Let \(F\) be an infinite field (of any characteristic) with algebraic closure \(\bar F\). Let \(W = \prod_{v \in \mathcal{I}} M_v\) be a finite product of smooth projective geometrically irreducible varieties over \(F\) of dimensions \(d_v \ge 1\), and let \(\mathcal{N}_r = \bigboxtimes_{v \in \mathcal{I}} \mathcal{N}_{r,v}\) (\(1 \le r \le R\)) be line bundles on \(W\) such that each \(\mathcal{N}_{r,v}\) is very ample or trivial on \(M_v\) and \(A(r) = \{v \in \mathcal{I} : \mathcal{N}_{r,v} \text{ is very ample}\}\) is nonempty. Then in the affine parameter space \(V := \prod_{r=1}^R H^0(W, \mathcal{N}_r)\), there is a nonempty Zariski-open subset \(\Omega \subset V\) defined over \(F\) such that for every \((\tilde h_1, \dots, \tilde h_R) \in \Omega(F)\), the closed subscheme \(Y = \{\tilde h_1 = \cdots = \tilde h_R = 0\} \subset W_F\) is smooth over \(F\) of pure codimension \(R\) (empty if \(R > \dim W\)).
\end{stmt}

\begin{proof}
Let \(B_{\mathrm{sing}} \subset V_{\bar F}\) be the image of the closed incidence locus \(\mathcal{Z} \subset W_{\bar F} \times V_{\bar F}\) of pairs \((x, \tilde h)\) where \(\tilde h_r(x) = 0\) for all \(r\) and \(d\tilde h_1(x), \dots, d\tilde h_R(x)\) are linearly dependent in \(\Omega^1_{W_{\bar F}, x}\) (locally trivializing each \(\mathcal{N}_r\) at \(x\)). Since \(W\) is proper, \(B_{\mathrm{sing}}\) is closed; it suffices to prove \(\dim B_{\mathrm{sing}} < \dim V\).

If \((x, \tilde h) \in \mathcal{Z}\), choose \(\lambda = (\lambda_1, \dots, \lambda_R) \in \bar F^R \setminus \{0\}\) with \(\sum_{r=1}^R \lambda_r d\tilde h_r(x) = 0\), and let \(S := \{r : \lambda_r \neq 0\} \neq \emptyset\). Set \(A(S) := \bigcup_{r \in S} A(r) \subset \mathcal{I}\), \(W_{A(S)} := \prod_{v \in A(S)} M_v\), and \(D(S) := \dim W_{A(S)} = \sum_{v \in A(S)} d_v \ge 1\). For each \(r \in S\), \(\mathcal{N}_r\) is pulled back from the very ample line bundle \(\mathcal{N}_r^\circ := \bigboxtimes_{v \in A(r)} \mathcal{N}_{r,v}\) on \(W_{A(r)}\), so \(H^0(W, \mathcal{N}_r) = H^0(W_{A(r)}, \mathcal{N}_r^\circ)\), and the conditions \(\tilde h_r(x) = 0\) (\(r \in S\)) and \(\sum_{r \in S} \lambda_r d\tilde h_r(x) = 0\) depend only on the projection \(x_S \in W_{A(S)}(\bar F)\) and \((\tilde h_r)_{r \in S} \in V_S := \prod_{r \in S} H^0(W, \mathcal{N}_r)\).

Because \(\mathcal{N}_r^\circ\) is very ample on \(W_{A(r)}\) (the Segre product of closed immersions is a closed immersion), its \(1\)-jet evaluation map \(H^0(W_{A(r)}, \mathcal{N}_r^\circ) \to \bar F \oplus \bigoplus_{v \in A(r)} \Omega^1_{M_v, x_v}\) at \(x_{A(r)}\) is surjective in every characteristic. Fix \(x_S \in W_{A(S)}(\bar F)\) and \([\lambda] \in (\bar F^\times)^S / \bar F^\times\), and consider the linear map
\[J_{S, x_S, \lambda} : V_S \longrightarrow \bar F^S \oplus \bigoplus_{v \in A(S)} \Omega^1_{M_v, x_v}, \qquad (\tilde h_r)_{r \in S} \longmapsto \left((\tilde h_r(x_S))_{r \in S}, \; \sum_{r \in S} \lambda_r d\tilde h_r(x_S)\right).\]
By \(1\)-jet surjectivity on each \(r \in S\) independently, we can prescribe \((\tilde h_r(x_S))_{r \in S}\) arbitrarily with zero differentials. Likewise, for each \(v \in A(S)\), choosing \(r_v \in S\) with \(v \in A(r_v)\) and using \(\lambda_{r_v} \neq 0\), \(1\)-jet surjectivity for \(r_v\) lets us prescribe \(d_v \tilde h_{r_v}(x_S) \in \Omega^1_{M_v, x_v}\) arbitrarily while keeping \(\tilde h_{r_v}(x_S) = 0\) and \(d_w \tilde h_{r_v}(x_S) = 0\) for all \(w \neq v\). Thus \(J_{S, x_S, \lambda}\) is surjective, so its kernel has codimension \(|S| + D(S)\) in \(V_S\). Letting \((x_S, [\lambda])\) vary over \(W_{A(S)} \times ((\bar F^\times)^S / \bar F^\times)\), the incidence locus for \(S\) has dimension
\[D(S) + (|S| - 1) + \big(\dim V_S - |S| - D(S)\big) \;=\; \dim V_S - 1 \;<\; \dim V_S.\]
Taking the union over all \(2^R - 1\) nonempty subsets \(S\) yields \(\dim B_{\mathrm{sing}} \le \dim V - 1 < \dim V\).
\end{proof}

\begin{stmt}{Corollary 4.2}
If \(F_\rho = \mathbb{F}_q(t^{1/p^\rho})\) is a global function field equipped with the \(t\)-adic valuation, then for any \((h_1, \dots, h_R) \in V(F_\rho)\) and any \(\delta_2 > 0\), there exists \((\tilde h_1, \dots, \tilde h_R) \in V(F_\rho)\) such that \(\|\tilde h_r - h_r\| \le \delta_2\) on \(W_{K^\flat}^{\mathrm{ad}}\) for all \(r\) and \(Y = \{\tilde h_1 = \cdots = \tilde h_R = 0\} \subset W_{F_\rho}\) is smooth over \(F_\rho\) of pure codimension \(R\).
\end{stmt}

\begin{proof}
Every nonempty \(t\)-adic open ball around \((h_1, \dots, h_R)\) in \(V(F_\rho)\) contains infinite product grids over \(F_\rho\), hence is Zariski-dense in \(V\) and intersects \(\Omega(F_\rho)\).
\end{proof}

\section{Localized Chern classes and three-step Kummer invariance across the tilt}

Let \(k\) have uniformizer \(\varpi\) and residue field \(\mathbb{F}_q\), let \(K = k(\varpi^{1/p^\infty})^\wedge\), \(K^\flat = \mathbb{F}_q((t^{1/p^\infty}))^\wedge\) (\(t = \varpi^\flat\)), \(C = \overline{K}^\wedge\), and \(C^\flat = (\overline{K^\flat})^\wedge\) (\cite[{\S{}9, p. 309}]{Sch12}). On the tautological toric model of \(W\) over \(\mathcal{O}_k\), each toric line bundle \(\mathcal{M}_r = \mathcal{O}(D_r)\) carries a canonical integral norm \(\|\cdot\|\) (\cite[{p. 306}]{Sch12}). Scaling each \(s_r\) by a power of \(\varpi\), we assume \(s_r \in H^0(W_{\mathcal{O}_k}, \mathcal{M}_r)\).

By Huber\textquotesingle s tubular neighborhood theorem (\cite[{Theorem 3.6(a)}]{Hub98}, which applies to any Zariski-closed subspace \(\overline{X}_K^{\mathrm{ad}}\) of a smooth rigid/adic space over a characteristic-\(0\) non-archimedean field without smoothness hypothesis on \(\overline{X}\); see \cite[{Proof of Theorem 9.6, p. 309}]{Sch12} and \cite[{\S{}1.4 and Remark 4.3}]{BKV25}), there exists an open neighborhood \(\widetilde{U} \subset W_K^{\mathrm{ad}}\) of \(\overline{X}_K^{\mathrm{ad}}\) (defined over \(K\), hence \(G_K\)-stable) such that for every integer \(\nu \ge 1\) and \(i \ge 0\),
\[H^i(\widetilde{U}_C, \mathbb{Z}/\ell^\nu\mathbb{Z}) \xrightarrow{\;\sim\;} H^i(\overline{X}_C^{\mathrm{ad}}, \mathbb{Z}/\ell^\nu\mathbb{Z}) \;\cong\; H^i(\overline{X}_C, \mathbb{Z}/\ell^\nu\mathbb{Z})\]
(using \cite[{Theorem 3.8.1}]{Hub96} = \cite[{Theorem 9.7}]{Sch12} and induction on \(\nu\) via the five lemma).

\begin{stmt}{Lemma 5.1}
There exists an integer \(a \ge 1\) such that, setting \(\epsilon := |\varpi|^a\),
\[T_r := \{x \in W_K^{\mathrm{ad}} : \|s_r(x)\| \ge \epsilon\}, \qquad Z_1^{(r)} := W_K^{\mathrm{ad}} \setminus T_r = \{x \in W_K^{\mathrm{ad}} : \|s_r(x)\| < \epsilon\},\]
each \(T_r\) is quasi-compact open in \(W_K^{\mathrm{ad}}\), each \(Z_1^{(r)}\) is closed, and \(Z_1 := \bigcap_{r=1}^R Z_1^{(r)}\) satisfies \(\overline{X}_K^{\mathrm{ad}} \subset Z_1 \subset \widetilde{U}\).
\end{stmt}

\begin{proof}
On each toric affinoid chart \(U_\sigma^{\mathrm{ad}}\), \(\{\|s_r\| \ge |\varpi|^a\}\) is a rational open subset, so \(T_r\) is quasi-compact open and \(Z_1^{(r)}\) is closed. Since \(W_K^{\mathrm{ad}}\) is spectral, the closed complement \(W_K^{\mathrm{ad}} \setminus \widetilde{U}\) is quasi-compact. At every analytic point \(x \in W_K^{\mathrm{ad}} \setminus \widetilde{U}\), continuity of the valuation on an adic space over \(\operatorname{Spa}(K, \mathcal{O}_K)\) implies that \(|\varpi(x)|\) is cofinal in the value group \(\Gamma_x\); since \(x \notin \overline{X}_K^{\mathrm{ad}}\), we have \(\|s_r(x)\| > 0\) for some \(r\), hence \(\|s_r(x)\| \ge |\varpi|^a\) for some integer \(a \ge 1\). By quasi-compactness, a single \(a \ge 1\) covers \(W_K^{\mathrm{ad}} \setminus \widetilde{U} \subset \bigcup_{r=1}^R T_r\), and taking complements gives \(\overline{X}_K^{\mathrm{ad}} \subset Z_1 \subset \widetilde{U}\).
\end{proof}

\subsection{\texorpdfstring{Relative Kummer classes, binomial \texorpdfstring{\(\ell^\nu\)}{l^nu}-th roots, and Kummer tilting}{Relative Kummer classes, binomial \textbackslash ell\^{}\textbackslash nu-th roots, and Kummer tilting}}

Fix \(\nu \ge 1\) and \(\Lambda_\nu := \mathbb{Z}/\ell^\nu\mathbb{Z}\). On the \'etale site of any adic or perfectoid space \(S\) over a complete non-archimedean field of residue characteristic \(p \neq \ell\), the Kummer sequence \(1 \to \mu_{\ell^\nu} \to \mathcal{O}_S^\times \xrightarrow{(\cdot)^{\ell^\nu}} \mathcal{O}_S^\times \to 1\) is exact. For an open subset \(T \subset S\) with closed complement \(A = S \setminus T\), any pair \((\mathcal{L}, s)\) with \(s \in H^0(S, \mathcal{L})\) nowhere vanishing on \(T\) defines a class \([\mathcal{L}, s|_T] \in H^1_A(S, \mathcal{O}_S^\times)\) and hence a localized first Chern class
\[c_1^A(\mathcal{L}, s) := \delta_A([\mathcal{L}, s|_T]) \;\in\; H^2_A(S, \mu_{\ell^\nu}),\]
which coincides directly with the localized divisor cycle class of \cite[{Cycle, D\'ef. 2.1.2, p. 138}]{SGA4h} and \cite[{Cycle, Lemme 2.3.6, p. 147}]{SGA4h} on algebraic varieties. From the long exact cohomology-with-supports sequence of the Kummer sequence, \(c_1^A\) satisfies:

\begin{itemize}
\tightlist
\item
  \textbf{Power rule:} \(c_1^A(\mathcal{L}^{\otimes d}, s^d) = d \cdot c_1^A(\mathcal{L}, s)\) for every \(d \ge 1\);
\item
  \textbf{Ratio invariance:} if \(s, s' \in H^0(S, \mathcal{L})\) are both nowhere vanishing on \(T\) and \(u := s'/s \in H^0(T, \mathcal{O}_T^\times)\) admits an \(\ell^\nu\)-th root in \(H^0(T, \mathcal{O}_T^\times)\), then \(c_1^A(\mathcal{L}, s') = c_1^A(\mathcal{L}, s)\) in \(H^2_A(S, \mu_{\ell^\nu})\).
\end{itemize}

\begin{stmt}{Lemma 5.2}
Let \(T\) be an adic or perfectoid space over an algebraically closed non-archimedean field \(E\) of residue characteristic \(p \neq \ell\) (in characteristic \(0\) or \(p\)) with pseudo-uniformizer \(\varpi_E\), and let \(u \in H^0(T, \mathcal{O}_T^\times)\) satisfy \(|u(x) - 1| \le |\varpi_E|^\eta\) on \(T\) for some \(\eta \in \mathbb{Q}_{>0}\). Then for every \(\nu \ge 1\), there exists a unique \(v \in H^0(T, \mathcal{O}_T^\times)\) with \(|v(x) - 1| \le |\varpi_E|^\eta\) and \(v^{\ell^\nu} = u\).
\end{stmt}

\begin{proof}
On every affinoid (or affinoid perfectoid) open \(U = \operatorname{Spa}(A, A^+) \subset T\), \(w := u - 1 \in \varpi_E^\eta A^+\). Since \(\ell \neq p\), the binomial coefficients \(\binom{1/\ell^\nu}{j}\) lie in \(\mathbb{Z}_{(p)}\), hence define elements of \(E^\circ\) in both characteristic \(0\) and characteristic \(p\). Thus \(v_U := \sum_{j=0}^\infty \binom{1/\ell^\nu}{j} w^j\) converges in \(1 + \varpi_E^\eta A^+ \subset A^\times\) with \(v_U^{\ell^\nu} = u|_U\). If \(v_1, v_2 \in 1 + \varpi_E^\eta A^+\) have \(v_1^{\ell^\nu} = v_2^{\ell^\nu}\), then \(\zeta := v_1/v_2 \in 1 + \varpi_E^\eta A^+\) satisfies \(0 = \zeta^{\ell^\nu} - 1 = (\zeta - 1)(\ell^\nu + z)\) with \(z \in \varpi_E^\eta A^+\); since \(\ell^\nu + z \in (A^+)^\times\), \(\zeta = 1\). By uniqueness, the local roots glue to \(v \in H^0(T, \mathcal{O}_T^\times)\).
\end{proof}

\begin{stmt}{Lemma 5.3}[Tilting of localized Kummer classes for toric line bundles]
Let \(\mathcal{W} = W_C^{\mathrm{perf}}\) with tilt \(\mathcal{W}^\flat = W_{C^\flat}^{\mathrm{perf}}\), and let \(A \subset \mathcal{W}\) be a closed subset with open complement \(T = \mathcal{W} \setminus A\), corresponding to \(A^\flat \subset \mathcal{W}^\flat\) and \(T^\flat = \mathcal{W}^\flat \setminus A^\flat\) under the tilting equivalence of \'etale topoi \(\mathcal{W}_{\text{\'et}} \simeq \mathcal{W}^\flat_{\text{\'et}}\) (\cite[{Theorem 7.12 and Theorem 8.5}]{Sch12}). Let \(\mathcal{O}(D)\) be a toric line bundle on \(\mathcal{W}\) (with tilt \(\mathcal{O}(D)^\flat\) on \(\mathcal{W}^\flat\)) and let \(g \in H^0(\mathcal{W}^\flat, \mathcal{O}(D)^\flat)\) be nowhere vanishing on \(T^\flat\) (so \(g^\sharp \in H^0(\mathcal{W}, \mathcal{O}(D))\) is nowhere vanishing on \(T\)). Then for every \(\nu \ge 1\), the tilting isomorphism \(H^2_A(\mathcal{W}, \mu_{\ell^\nu}) \xrightarrow{\sim} H^2_{A^\flat}(\mathcal{W}^\flat, \mu_{\ell^\nu})\) sends \(c_1^A(\mathcal{O}(D), g^\sharp)\) to \(c_1^{A^\flat}(\mathcal{O}(D)^\flat, g)\).
\end{stmt}

\begin{proof}
On every object \(U \to \mathcal{W}\) of \(\mathcal{W}_{\text{\'et}}\) (corresponding to \(U^\flat \to \mathcal{W}^\flat\) in \(\mathcal{W}^\flat_{\text{\'et}}\) by \cite[{Theorem 7.12}]{Sch12}), the multiplicative sharp map \(\sharp : \mathcal{O}_{\mathcal{W}^\flat}^\times(U^\flat) \to \mathcal{O}_{\mathcal{W}}^\times(U)\) is functorial and defines a morphism of \'etale sheaves \(\sharp : \mathcal{O}_{\mathcal{W}^\flat}^\times \to \mathcal{O}_{\mathcal{W}}^\times\) on \(\mathcal{W}_{\text{\'et}} \simeq \mathcal{W}^\flat_{\text{\'et}}\). Since \(\sharp\) is multiplicative, it yields a morphism of Kummer exact sequences:
\[\begin{array}{ccccccccc}
1 & \to & \mu_{\ell^\nu, \mathcal{W}^\flat} & \to & \mathcal{O}_{\mathcal{W}^\flat}^\times & \xrightarrow{(\cdot)^{\ell^\nu}} & \mathcal{O}_{\mathcal{W}^\flat}^\times & \to & 1 \\
& & \downarrow \sharp_{\mu} & & \downarrow \sharp & & \downarrow \sharp & & \\
1 & \to & \mu_{\ell^\nu, \mathcal{W}} & \to & \mathcal{O}_{\mathcal{W}}^\times & \xrightarrow{(\cdot)^{\ell^\nu}} & \mathcal{O}_{\mathcal{W}}^\times & \to & 1.
\end{array}\]
On every perfectoid ring \(R\), an element \(x = (x_0, x_1, \dots) \in \varprojlim_{z \mapsto z^p} R = R^\flat\) lies in \(\ker(\sharp : (R^\flat)^\times \to R^\times)\) if and only if \(x_0 = 1\), hence \(x_n^{p^n} = 1\) for every \(n \ge 0\); if also \(x^{\ell^\nu} = 1\), then \(\gcd(p^n, \ell^\nu) = 1\) forces \(x_n = 1\) for all \(n\), so \(\sharp_\mu\) is injective. Conversely, every \(\zeta \in \mu_{\ell^\nu}(R)\) admits the unique compatible \(p\)-power root system \((\zeta^{p^{-n} \bmod \ell^\nu})_{n \ge 0} \in \mu_{\ell^\nu}(R^\flat)\). Thus \(\sharp_\mu : \mu_{\ell^\nu, \mathcal{W}^\flat} \xrightarrow{\sim} \mu_{\ell^\nu, \mathcal{W}}\) is an isomorphism of \'etale sheaves. Throughout the sequel, we identify the Tate twists \(\Lambda_\nu(1) = \mu_{\ell^\nu}\) over \(C\) and \(C^\flat\), equivariantly for \(G_K \cong G_{K^\flat}\), via \(\sharp_\mu\). On the standard toric affinoid cover \(\{U_\sigma^{\mathrm{perf}}\}\) of \(\mathcal{W}\), the transition cocycles of \(\mathcal{O}(D)\) are monomials \(\chi^{u_{\sigma\tau}}\), which satisfy \((\chi^{u_{\sigma\tau}})^\sharp = \chi^{u_{\sigma\tau}}\), and the local expressions \(g_\sigma \in \mathcal{O}^\times(U_\sigma^{\mathrm{perf},\flat} \cap T^\flat)\) satisfy \(g_\sigma = \chi^{u_{\sigma\tau}} g_\tau\), hence \(g_\sigma^\sharp = \chi^{u_{\sigma\tau}} g_\tau^\sharp\). Thus \(\sharp_* : H^1_{A^\flat}(\mathcal{W}^\flat, \mathcal{O}_{\mathcal{W}^\flat}^\times) \to H^1_A(\mathcal{W}, \mathcal{O}_{\mathcal{W}}^\times)\) sends \([\mathcal{O}(D)^\flat, g|_{T^\flat}]\) to \([\mathcal{O}(D), g^\sharp|_T]\). Functoriality of the connecting homomorphism \(\delta\) gives \(\sharp_{\mu, *} c_1^{A^\flat}(\mathcal{O}(D)^\flat, g) = c_1^A(\mathcal{O}(D), g^\sharp)\).
\end{proof}

\subsection{Three-step Kummer invariance across the tilt}

Let \(W_C^{\mathrm{perf}} \sim \varprojlim_\varphi W_C^{\mathrm{ad}}\) be Scholze\textquotesingle s perfectoid cover with tilt \(W_{C^\flat}^{\mathrm{perf}} \sim \varprojlim_F W_{C^\flat}^{\mathrm{ad}}\), level-\(0\) projection \(\mathrm{pr}_W : W_C^{\mathrm{perf}} \to W_C^{\mathrm{ad}}\), and tilted topos projection \(\tau_{\mathrm{tilt}} : (W_{C^\flat}^{\mathrm{ad}})_{\text{\'et}} \simeq (W_C^{\mathrm{perf}})_{\text{\'et}} \to (W_C^{\mathrm{ad}})_{\text{\'et}}\) (\cite[{Theorem 8.5}]{Sch12}). Set \(A_r := \mathrm{pr}_W^{-1}(Z_{1, C}^{(r)}) \subset W_C^{\mathrm{perf}}\), with corresponding closed subset \(A_r^\flat \subset W_{C^\flat}^{\mathrm{ad}}\) and open complement \(T_{r,\flat} := W_{C^\flat}^{\mathrm{ad}} \setminus A_r^\flat\).

\begin{stmt}{Proposition 5.4}[Three-step Kummer invariance]
There exist \(\kappa \ge 0\), a global function field \(F_\rho = \mathbb{F}_q(t^{1/p^\rho}) \subset K^\flat\), and global sections \(\tilde h_r \in H^0(W_{F_\rho}, \mathcal{M}_r^{\otimes p^\kappa})\) (\(1 \le r \le R\)) such that:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \(Y := \{\tilde h_1 = \cdots = \tilde h_R = 0\} \subset W_{F_\rho}\) is smooth over \(F_\rho\) of pure codimension \(R\);
\item
  \(Y_{r, C^\flat}^{\mathrm{ad}} \subset A_r^\flat\) for all \(r\) (where \(Y_r = \{\tilde h_r = 0\}\)), so \(Y_{C^\flat}^{\mathrm{ad}} \subset \tau_{\mathrm{tilt}}^{-1}(Z_{1, C}) \subset \tau_{\mathrm{tilt}}^{-1}(\widetilde{U}_C)\);
\item
  for every \(\nu \ge 1\) and \(1 \le r \le R\), under the tilting isomorphism \(H^2_{A_r}(W_C^{\mathrm{perf}}, \mu_{\ell^\nu}) \xrightarrow{\sim} H^2_{A_r^\flat}(W_{C^\flat}^{\mathrm{ad}}, \mu_{\ell^\nu})\),
  \[p^\kappa \cdot \mathrm{pr}_W^* c_1^{Z_1^{(r)}}(\mathcal{M}_r, s_r) \;=\; \iota_{r, *} c_1^{Y_{r, C^\flat}^{\mathrm{ad}}}\!\left(\mathcal{M}_{r, C^\flat}^{\otimes p^\kappa}, \, \tilde h_r\right) \;\in\; H^2_{A_r^\flat}(W_{C^\flat}^{\mathrm{ad}}, \mu_{\ell^\nu}).\]
\end{enumerate}
\end{stmt}

\begin{proof}
\emph{Step 1 (Approximation and tilting across \(\sharp\)).} Set \(\varpi_K := \varpi^{1/p} \in K^\circ\), so that \(|p| \le |\varpi| = |\varpi_K|^p < 1\) (satisfying the normalization \(|p| \le |\varpi_K| < 1\) of \cite[{\S{}3, p. 264}]{Sch12}). Consider the completed graded perfectoid \(K\)-algebra \(R_r := \widehat{\bigoplus}_{j \in \mathbb{Z}[p^{-1}]_{\ge 0}} H^0(W_K^{\mathrm{perf}}, \mathcal{O}(j D_r))\) of \cite[{Proof of Proposition 8.7, p. 306}]{Sch12}, with tilt \(R_r^\flat = \widehat{\bigoplus}_{j \in \mathbb{Z}[p^{-1}]_{\ge 0}} H^0(W_{K^\flat}^{\mathrm{perf}}, \mathcal{O}(j D_r))\). By \cite[{Proof of Proposition 8.7, p. 306}]{Sch12} (\emph{``the analogue of Lemma 6.5 holds true for \(R\), with the same proof''}---inducting on \(c\) via the rational subsets \(U_c = \{|g_c(x)| \le |\varpi_K^\flat|^c\}\) and \cite[{Lemma 6.4, p. 285}]{Sch12} to expand \(f - g_c^\sharp\) in homogeneous fractional powers of \(g_c^\sharp / \varpi_K^c\) and lift coefficients modulo \(\varpi_K\) via \(R_r^\circ / \varpi_K \cong R_r^{\flat \circ} / \varpi_K^\flat\)), applying \cite[{Lemma 6.5, p. 288}]{Sch12} with pseudo-uniformizer \(\varpi_K\), \(c = p a\), and \(\varepsilon = 1/2\) (so \(|\varpi_K|^{1/2} = |\varpi|^{1/(2p)}\) and \(|\varpi_K|^{pa} = |\varpi|^a\)) yields a homogeneous element \(g_r \in H^0(W_{K^\flat}^{\mathrm{perf}}, \mathcal{O}(D_r)) \subset R_r^{\flat \circ}\) such that for every point \(\tilde x \in \operatorname{Spa}(R_r, R_r^\circ)\),
\[| g_r^\sharp(\tilde x) - (\mathrm{pr}_W^* s_r)(\tilde x) | \;\le\; |\varpi|^{1/(2p)} \max\!\big(|(\mathrm{pr}_W^* s_r)(\tilde x)|, \; |\varpi|^a\big).\]
To transfer this inequality pointwise to \(W_C^{\mathrm{perf}}\) (even when \(D_r\) is merely base-point-free rather than ample), cover \(W_C^{\mathrm{perf}}\) by its standard toric affinoid opens \(U_\sigma^{\mathrm{perf}}\) corresponding to maximal cones \(\sigma\). Because \(\mathcal{M}_r = \mathcal{O}(D_r)\) is base-point-free on the smooth projective toric variety \(W\), on each \(U_\sigma\) there is a unique Cartier-divisor monomial \(\chi^{u_\sigma} \in H^0(W, \mathcal{O}(D_r))\) generating \(\mathcal{O}(D_r)|_{U_\sigma}\) over \(\mathcal{O}_K\); every monomial \(\chi^u\) (\(u \in M[p^{-1}]\)) appearing in \(H^0(W_K^{\mathrm{perf}}, \mathcal{O}(j D_r))\) satisfies \(u - j u_\sigma \in \sigma^\vee \cap M[p^{-1}]\), so dividing degree-\(j\) elements by \(\chi^{j u_\sigma}\) defines a continuous bounded ring homomorphism \(\mathrm{dehom}_\sigma : R_r \to \mathcal{O}(U_\sigma^{\mathrm{perf}})\) (sending \(R_r^\circ\) into \(\mathcal{O}^+(U_\sigma^{\mathrm{perf}})\) and commuting with \(\sharp\) because \((\chi^{j u_\sigma})^\sharp = \chi^{j u_\sigma}\)). Pulling back any point \(x \in U_\sigma^{\mathrm{perf}}\) along \(\mathrm{dehom}_\sigma\) produces a point \(\tilde x \in \operatorname{Spa}(R_r, R_r^\circ)\) satisfying \(|f(\tilde x)| = \|f(x)\|\) for every homogeneous \(f \in R_r\) (and likewise on \(R_r^\flat\)). Hence for every \(x \in W_C^{\mathrm{perf}}\),
\[\| g_r^\sharp(x) - (\mathrm{pr}_W^* s_r)(x) \| \;\le\; |\varpi|^{1/(2p)} \max\!\big(\|(\mathrm{pr}_W^* s_r)(x)\|, \; |\varpi|^a\big).\]
On \(\mathrm{pr}_W^{-1}(T_r) = \{\|\mathrm{pr}_W^* s_r\| \ge |\varpi|^a\}\), this gives \(\|g_r^\sharp / \mathrm{pr}_W^* s_r - 1\| \le |\varpi|^{1/(2p)} < 1\) and \(\|g_r\| = \|g_r^\sharp\| = \|\mathrm{pr}_W^* s_r\| \ge |\varpi|^a\). By ratio invariance (\S{}5.1) and Lemma 5.2 (with \(\eta = 1/(2p)\)), \(\mathrm{pr}_W^* c_1^{Z_1^{(r)}}(\mathcal{M}_r, s_r) = c_1^{A_r}(\mathcal{M}_r, g_r^\sharp)\) in \(H^2_{A_r}(W_C^{\mathrm{perf}}, \mu_{\ell^\nu})\). By Lemma 5.3, this class tilts to \(c_1^{A_r^\flat}(\mathcal{M}_{r, C^\flat}, g_r) \in H^2_{A_r^\flat}(W_{C^\flat}^{\mathrm{perf}}, \mu_{\ell^\nu})\).

\emph{Step 2 (Algebraization in characteristic \(p\)).} Since \(\bigcup_{\rho \ge 0} \mathbb{F}_q(t^{1/p^\rho})\) is dense in \(K^\flat\) and \(H^0(W_{K^\flat}^{\mathrm{perf}}, \mathcal{O}(D_r))\) has Banach basis \(\{\chi^u : u \in M[p^{-1}], \, \langle u, v_i \rangle \ge -a_{r,i}\}\) (\cite[{p. 304}]{Sch12}), there exist \(\rho \ge 0\), a common \(\kappa \ge 0\) (large enough that \(\mathcal{M}_r^{\otimes p^\kappa}\) satisfies the very-ampleness hypothesis of Theorem 4.1 on every active factor \(v \in A(r)\)), and finite sums
\[g'_r \in \bigoplus_{\substack{u \in \frac{1}{p^\kappa} M \\ \langle u, v_i \rangle \ge -a_{r,i}}} F_\rho \chi^u \;\subset\; H^0(W_{K^\flat}^{\mathrm{perf}}, \mathcal{O}(D_r)) \qquad (F_\rho := \mathbb{F}_q(t^{1/p^\rho}))\]
with \(\|g'_r - g_r\| \le |t|^{a+1}\) on \(W_{C^\flat}^{\mathrm{perf}}\). On \(T_{r,\flat}\), \(\|g_r\| \ge |t|^a\), so \(\|g'_r / g_r - 1\| \le |t| < 1\). By ratio invariance (\S{}5.1) and Lemma 5.2, \(c_1^{A_r^\flat}(\mathcal{M}_{r, C^\flat}, g_r) = c_1^{A_r^\flat}(\mathcal{M}_{r, C^\flat}, g'_r)\). Setting \(h_r := (g'_r)^{p^\kappa} \in H^0(W_{F_\rho}, \mathcal{M}_r^{\otimes p^\kappa})\), we have \(\|h_r\| \ge |t|^{a p^\kappa}\) on \(T_{r,\flat}\), and by the power rule and \cite[{Corollary 7.19, p. 303}]{Sch12} (identifying \((W_{C^\flat}^{\mathrm{perf}})_{\text{\'et}} \simeq (W_{C^\flat}^{\mathrm{ad}})_{\text{\'et}}\) at level \(0\), where \(h_r\) pulls back to \((g'_r)^{p^\kappa}\)), \(p^\kappa \cdot c_1^{A_r^\flat}(\mathcal{M}_{r, C^\flat}, g'_r) = c_1^{A_r^\flat}(\mathcal{M}_{r, C^\flat}^{\otimes p^\kappa}, h_r)\) in \(H^2_{A_r^\flat}(W_{C^\flat}^{\mathrm{ad}}, \mu_{\ell^\nu})\).

\emph{Step 3 (Bertini smoothing in characteristic \(p\)).} By Corollary 4.2 applied over \(F_\rho\) with \(\delta_2 = |t|^{a p^\kappa + 1}\), choose \(\tilde h_r \in H^0(W_{F_\rho}, \mathcal{M}_r^{\otimes p^\kappa})\) with \(\|\tilde h_r - h_r\| \le |t|^{a p^\kappa + 1}\) on \(W_{C^\flat}^{\mathrm{ad}}\) such that \(Y = \{\tilde h_1 = \cdots = \tilde h_R = 0\} \subset W_{F_\rho}\) is smooth over \(F_\rho\) of pure codimension \(R\). On \(T_{r,\flat}\), \(\|\tilde h_r / h_r - 1\| \le |t| < 1\), so \(\tilde h_r\) is nowhere vanishing on \(T_{r,\flat}\) (proving (2)) and by ratio invariance (\S{}5.1) and Lemma 5.2, \(c_1^{A_r^\flat}(\mathcal{M}_{r, C^\flat}^{\otimes p^\kappa}, h_r) = c_1^{A_r^\flat}(\mathcal{M}_{r, C^\flat}^{\otimes p^\kappa}, \tilde h_r) = \iota_{r, *} c_1^{Y_{r, C^\flat}^{\mathrm{ad}}}(\mathcal{M}_{r, C^\flat}^{\otimes p^\kappa}, \tilde h_r)\).
\end{proof}

\section{Proof of Theorem B}

Replacing \(k\) by a finite extension, we split all factors of \(B\), all bundles, and all geometric connected components of \(X\) over \(k\). Write \(d_X := \dim X = \dim B - R\) and \(d_{\widehat{X}} := \dim \widehat{X} = d_X + 2\delta = N - R\), and let \(Y \subset W_{F_\rho}\) be constructed by Proposition 5.4. Since \(\widetilde{U}\) is defined over \(K\) and \(Y\) over \(F_\rho \subset K^\flat\), the diagram of \'etale topoi \((Y_{C^\flat}^{\mathrm{ad}})_{\text{\'et}} \to (\tau_{\mathrm{tilt}}^{-1}(\widetilde{U}_C))_{\text{\'et}} \to (\widetilde{U}_C)_{\text{\'et}} \leftarrow (\overline{X}_C^{\mathrm{ad}})_{\text{\'et}}\) is \(G_K\)-equivariant (identifying \(G_K \cong G_{K^\flat}\), \cite[{Theorem 3.7 and \S{}9, p. 310}]{Sch12}). Inverting \(H^*(\widetilde{U}_C, \Lambda_\nu) \xrightarrow{\sim} H^*(\overline{X}_C, \Lambda_\nu)\) and passing to \(\mathbb{Q}_\ell\)-cohomology yields a \(G_K\)-equivariant graded ring homomorphism \(f^* : H^*(\overline{X}_C, \mathbb{Q}_\ell) \to H^*(Y_{C^\flat}, \mathbb{Q}_\ell)\) (\cite[{Lemma 9.8}]{Sch12}). Composing with the \(G_K\)-equivariant injection \(\Psi_{i, -\delta} : H^i(X_C, \mathbb{Q}_\ell)(-\delta) \hookrightarrow H^{i+2\delta}(\overline{X}_C, \mathbb{Q}_\ell)^\chi\) of Proposition 3.3(1)--(2) gives a \(G_K\)-equivariant map
\[\alpha_i := f^* \circ \Psi_{i, -\delta} : H^i(X_C, \mathbb{Q}_\ell)(-\delta) \longrightarrow H^{i + 2\delta}(Y_{C^\flat}, \mathbb{Q}_\ell).\]

\begin{stmt}{Theorem 6.1}
For every \(i \ge 0\), \(\alpha_i : H^i(X_C, \mathbb{Q}_\ell)(-\delta) \to H^{i+2\delta}(Y_{C^\flat}, \mathbb{Q}_\ell)\) is injective (and \(Y\) is nonempty of pure dimension \(d_{\widehat{X}} = N - R\)).
\end{stmt}

\begin{proof}
Let \(a_0 \in H^i(X_C, \mathbb{Q}_\ell)\) be nonzero, and choose a connected component \(X_{\alpha_0}\) of \(X\) (of dimension \(d_X\)) on which \(a_0|_{X_{\alpha_0}} \neq 0\). By Poincar\'e duality on \(X_{\alpha_0}\) (\cite[{Arcata, VI, Th\'eor\`eme 3.1, p. 71}]{SGA4h}), pick \(b_0 \in H^{2 d_X - i}(X_C, \mathbb{Q}_\ell(d_X))\) supported on \(X_{\alpha_0}\) (so \(b_0|_{X_\alpha} = 0\) for \(\alpha \neq \alpha_0\)) with \(\int_{X_{\alpha_0}} a_0 \cup b_0 \neq 0\). Set
\[a := \Psi_{i, 0}(a_0) \in H^{i+2\delta}(\overline{X}_C, \mathbb{Q}_\ell(\delta))^\chi, \qquad b := \Psi_{2 d_X - i, d_X}(b_0) \in H^{2 d_{\widehat{X}} - i - 2\delta}(\overline{X}_C, \mathbb{Q}_\ell(d_X + \delta))^\chi,\]
so \(a \cup b \in H^{2 d_{\widehat{X}}}(\overline{X}_C, \mathbb{Q}_\ell(d_{\widehat{X}}))\) (since \(d_X + 2\delta = d_{\widehat{X}}\)). Scaling by a power of \(\ell\), represent \(a, b\) by compatible classes \((a_\nu), (b_\nu)\) in \(H^*(\overline{X}_C, \Lambda_\nu(\delta))\) and \(H^*(\overline{X}_C, \Lambda_\nu(d_X + \delta))\), with unique lifts \(\tilde a_\nu, \tilde b_\nu\) on \(\widetilde{U}_C\).

Form \(\gamma_\nu := \prod_{r=1}^R c_1^{Z_1^{(r)}}(\mathcal{M}_r, s_r) \in H^{2R}_{Z_{1, C}}(W_C^{\mathrm{ad}}, \Lambda_\nu(R)) \cong H^{2R}_{Z_{1, C}}(\widetilde{U}_C, \Lambda_\nu(R))\) (excision for \(Z_{1, C} \subset \widetilde{U}_C\)), and let
\[\Theta_\nu := \operatorname{push}\big((\tilde a_\nu \cup \tilde b_\nu) \cup \gamma_\nu\big) \;\in\; H^{2N}(W_C^{\mathrm{ad}}, \Lambda_\nu(N)) \;\cong\; H^{2N}(W_C, \Lambda_\nu(N))\]
(since \(d_{\widehat{X}} + R = N\)), defining \(\Theta = (\Theta_\nu)_{\nu \ge 1} \in H^{2N}(W_C, \mathbb{Q}_\ell(N))\).

\emph{Evaluation 1 (Tilting to \(Y\)).} Under the isomorphism \(\tau_{\mathrm{tilt}}^* : H^{2N}(W_C^{\mathrm{ad}}, \Lambda_\nu(N)) \xrightarrow{\sim} H^{2N}(W_{C^\flat}^{\mathrm{ad}}, \Lambda_\nu(N))\) (\cite[{Proposition 8.6}]{Sch12}), naturality of cup products with supports, of the \(H^*(S)\)-module structure on \(H^*_A(S)\), and of forgetting supports under the morphism of topoi \(\tau_{\mathrm{tilt}}\) (\cite[{Theorem 8.5(v) and Lemma 9.8}]{Sch12}), together with Proposition 5.4(3), give
\[p^{\kappa R} \cdot \tau_{\mathrm{tilt}}^*(\Theta_\nu) \;=\; \operatorname{push}\!\left(\tau_{\mathrm{tilt}}^*(\tilde a_\nu \cup \tilde b_\nu) \cup \prod_{r=1}^R \iota_{r, *} c_1^{Y_{r, C^\flat}^{\mathrm{ad}}}(\mathcal{M}_{r, C^\flat}^{\otimes p^\kappa}, \tilde h_r)\right) \;\in\; H^{2N}(W_{C^\flat}^{\mathrm{ad}}, \Lambda_\nu(N)).\]
Since \(Y = Y_1 \cap \cdots \cap Y_R\) is a smooth complete intersection of pure codimension \(R\) in \(W_{C^\flat}\), the Jacobian criterion implies that \(d\tilde h_1, \dots, d\tilde h_R\) are linearly independent along \(Y_{C^\flat}\), so the closed locus inside \(Y_1 \cap \cdots \cap Y_r\) where \(d\tilde h_1, \dots, d\tilde h_r\) fail to be linearly independent (or where \(Y_1 \cap \cdots \cap Y_r\) has codimension \(< r\)) misses \(Y_{C^\flat}\); removing it yields a Zariski-open neighborhood \(U'_Y \subset W_{C^\flat}\) of \(Y_{C^\flat}\) on which every partial intersection \(Y_1 \cap \cdots \cap Y_r\) (\(1 \le r \le R\)) is smooth of pure codimension \(r\). Excising to \(U'_Y\) and applying \cite[{Theorem 9.7}]{Sch12} together with \cite[{Cycle, Lemme 2.3.6 (p. 147), Th\'eor\`eme 2.3.8(i),(iii) (pp. 148--150), and Remarque 2.3.9 (p. 150)}]{SGA4h} inductively for \(r = 1, \dots, R\) identifies \(\prod_{r=1}^R c_1^{Y_r}(\mathcal{M}_{r, C^\flat}^{\otimes p^\kappa}, \tilde h_r)\) with \(\operatorname{cl}_{W_{C^\flat}}(Y_{C^\flat}) \in H^{2R}_{Y_{C^\flat}}(W_{C^\flat}, \Lambda_\nu(R))\). Passing to the inverse limit in \(\nu\) and tensoring with \(\mathbb{Q}_\ell\) yields
\[p^{\kappa R} \cdot \tau_{\mathrm{tilt}}^*(\Theta) \;=\; (i_Y)_*\big(f^*(a) \cup f^*(b)\big) \;\in\; H^{2N}(W_{C^\flat}, \mathbb{Q}_\ell(N)).\]

\emph{Evaluation 2 (Algebraic pullback to \(\widetilde{W}_C\)).} Because each \(c_1^{Z_1^{(r)}}(\mathcal{M}_r, s_r)\) is the pushforward of the algebraic divisor class \(c_r^{\mathrm{alg}} = c_1^{\{s_r = 0\}}(\mathcal{M}_r, s_r)\), \(\gamma_\nu\) is the pushforward of \(\gamma_\nu^{\mathrm{alg}} := c_1^{\mathrm{alg}} \cup \cdots \cup c_R^{\mathrm{alg}} \in H^{2R}_{\overline{X}_C}(W_C, \Lambda_\nu(R))\). Since the action of \(H^*(\widetilde{U}_C, \Lambda_\nu)\) on \(H^*_{\overline{X}_C^{\mathrm{ad}}}(\widetilde{U}_C, \Lambda_\nu) = H^*(\overline{X}_C^{\mathrm{ad}}, Ri^! \Lambda_\nu)\) factors through \(i^* : H^*(\widetilde{U}_C, \Lambda_\nu) \to H^*(\overline{X}_C^{\mathrm{ad}}, \Lambda_\nu)\), we have \(\Theta = \operatorname{push}((a \cup b) \cup \gamma^{\mathrm{alg}}) \in H^{2N}(W_C, \mathbb{Q}_\ell(N))\).

Pull back along the birational morphism \(\mu : \widetilde{W}_C \to W_C\) (which preserves the trace isomorphism \(\int_{\widetilde{W}_C} \mu^*(\Theta) = \int_{W_C} \Theta\)). Recall \(Z_{\mathrm{bad}} := Z_E \cup \widehat{X}'_C \subset Z\). Over \(\widetilde{W}_C \setminus Z_{\mathrm{bad}}\), we have \(Z \setminus Z_{\mathrm{bad}} = \widehat{X}_C \setminus E \subset \widetilde{W}_C \setminus E_{\widetilde{W}}\), where the \(R\) Cartier divisors \(D_r' := \{\mu^*(s_r) = 0\}\) intersect set-theoretically in the smooth closed subvariety \(\bigsqcup_\alpha (\widehat{X}_{\alpha, C} \setminus E)\) of pure codimension \(R\) (Lemma 3.1(1)). Because \(\widetilde{W}_C \setminus Z_{\mathrm{bad}}\) is regular (hence Cohen--Macaulay), the \(R\) local equations \(\mu^*(s_1), \dots, \mu^*(s_R)\) form a regular sequence at every point of \(\widehat{X}_C \setminus E\), so by Cohen--Macaulay unmixedness every partial intersection \(D'_1 \cap \cdots \cap D'_r\) has pure codimension \(r\) locally along \(\widehat{X}_C \setminus E\); removing the finitely many irreducible components of \(D'_1 \cap \cdots \cap D'_r\) (\(1 \le r \le R\)) of codimension \(< r\) (which all miss \(\widehat{X}_C \setminus E\)) leaves a Zariski-open neighborhood \(U' \subset \widetilde{W}_C \setminus Z_{\mathrm{bad}}\) of \(\widehat{X}_C \setminus E\) on which every partial intersection \(D'_1 \cap \cdots \cap D'_r\) has pure codimension \(r\). Excising to \(U'\) and applying \cite[{Cycle, Lemme 2.3.6, Th\'eor\`eme 2.3.8(i),(iii), and Remarque 2.3.9}]{SGA4h} inductively (since \((\mu^*(s_1), \dots, \mu^*(s_R))\) is a regular sequence in the regular local ring \(\mathcal{O}_{\widetilde{W}, \eta_\alpha}\) at the generic point of each component \(\widehat{X}_{\alpha, C} \setminus E\), so all higher \(\operatorname{Tor}\)\textquotesingle s vanish),
\begin{gather*}\mu^*(\gamma^{\mathrm{alg}})|_{\widetilde{W}_C \setminus Z_{\mathrm{bad}}} \;=\; \sum_\alpha m_\alpha \cdot \operatorname{cl}(\widehat{X}_{\alpha, C} \setminus E), \\ m_\alpha := \operatorname{length}_{\mathcal{O}_{\widetilde{W}, \eta_\alpha}}\!\left(\mathcal{O}_{\widetilde{W}, \eta_\alpha} / (\mu^*(s_1), \dots, \mu^*(s_R))\right) \in \mathbb{Z}_{\ge 1}.\end{gather*}
Because all finite-level cohomology groups with supports in \(Z_{\mathrm{bad}}\) and \(Z\) are finite, \(\varprojlim_\nu\) is exact, yielding the localization sequence \(H^{2R}_{Z_{\mathrm{bad}}}(\widetilde{W}_C, \mathbb{Q}_\ell(R)) \to H^{2R}_Z(\widetilde{W}_C, \mathbb{Q}_\ell(R)) \to H^{2R}_{Z \setminus Z_{\mathrm{bad}}}(\widetilde{W}_C \setminus Z_{\mathrm{bad}}, \mathbb{Q}_\ell(R))\). Hence there exists \(\beta \in H^{2R}_{Z_{\mathrm{bad}}}(\widetilde{W}_C, \mathbb{Q}_\ell(R))\) such that
\[\mu^*(\gamma^{\mathrm{alg}}) \;=\; \sum_\alpha m_\alpha \cdot \iota_{\widehat{X}_\alpha, *} \operatorname{cl}(\widehat{X}_{\alpha, C}) \;+\; \iota_{Z_{\mathrm{bad}}, *}(\beta) \;\in\; H^{2R}_Z(\widetilde{W}_C, \mathbb{Q}_\ell(R)).\]
Cupping with \(\mu^*(a) \cup \mu^*(b) \in H^{2 d_{\widehat{X}}}(Z, \mathbb{Q}_\ell(d_{\widehat{X}}))\): the excess term equals \(\iota_{Z_{\mathrm{bad}}, *}((\mu^*(a)|_{Z_{\mathrm{bad}}} \cup \mu^*(b)|_{Z_{\mathrm{bad}}}) \cup \beta) = 0\) because \(\mu^*(a)|_{Z_{\mathrm{bad}}} = 0\) (Proposition 3.3(2)). Since \(b_0\) is supported solely on \(X_{\alpha_0}\), Proposition 3.3(3) gives
\[\int_{W_C} \Theta \;=\; \int_{\widetilde{W}_C} \mu^*(\Theta) \;=\; m_{\alpha_0} \left(\prod_{j=1}^t (-1)^{k_j(k_j - 1)/2} k_j!\right) \int_{X_{\alpha_0, C}} a_0 \cup b_0 \;\neq\; 0.\]
Therefore \(\Theta \neq 0\), so by Evaluation 1, \((i_Y)_*(f^*(a) \cup f^*(b)) = p^{\kappa R} \tau_{\mathrm{tilt}}^*(\Theta) \neq 0\), whence \(\alpha_i(a_0) = f^*(a) \neq 0\) (after untwisting by \((-\delta)\)).
\end{proof}

\begin{proof}[Proof of Theorem B]
Since \(Y \subset W_{F_\rho}\) is smooth projective over the global function field \(F_\rho = \mathbb{F}_q(t^{1/p^\rho})\), it spreads out to a smooth proper morphism \(f : \mathcal{Y} \to C_{\mathrm{base}} \setminus \{0\}\) over a nonempty open curve \(C_{\mathrm{base}} \setminus \{0\} \subset \mathbb{P}^1_{\mathbb{F}_q}\). By \cite[{Corollaire 3.3.9 (p. 207) and Exemple 3.4.11 (p. 210)}]{Del80} (pointwise purity of \(R^{i+2\delta} f_* \overline{\mathbb{Q}}_\ell\)) and \cite[{Th\'eor\`eme 1.8.4 (pp. 175--176)}]{Del80} (\cite[{Theorem 9.4}]{Sch12}), the \(G_{K^\flat}\)-representation \(W_{\mathrm{coh}} := H^{i+2\delta}(Y_{C^\flat}, \overline{\mathbb{Q}}_\ell)\) satisfies weight-monodromy centered at \(w_0 = i + 2\delta\) (note \(G_{K^\flat} \cong G_{\mathbb{F}_q((t^{1/p^\rho}))}\)).

Choose a finite extension \(K'' / K\) (corresponding to a finite extension of \(k\), with residue cardinality \(q''\)) such that the inertia group \(I_{K''}\) acts unipotently on both \(V := H^i(X_C, \overline{\mathbb{Q}}_\ell)(-\delta)\) and \(W_{\mathrm{coh}}\); since \(K/k\) is totally ramified pro-\(p\) and \(K''/K\) is finite, \(I_{K''}\) still maps onto an open subgroup of \(\mathbb{Z}_\ell(1)\), so the monodromy operator \(N\) is unchanged. Restricting the \(G_K\)-equivariant injection of Theorem 6.1 to \(G_{K''}\) embeds \(V\) into \(W_{\mathrm{coh}}\) without modifying the construction. By Corollary 2.2, \(V\) is weight-symmetric around \(w_0 = i + 2\delta\) for any lift \(\Phi \in G_{K''}\) of geometric Frobenius. Applying Lemma 2.1 to \((G_{K''}, \Phi, N)\) shows that \(V = H^i(X_C, \overline{\mathbb{Q}}_\ell)(-\delta)\) satisfies weight-monodromy centered at \(i + 2\delta\). Untwisting by \((\delta)\) shows that \(H^i(X_C, \overline{\mathbb{Q}}_\ell)\) satisfies weight-monodromy centered at \(i\) over \(K''\), and hence over \(k\) (\cite[{\S{}9, p. 309}]{Sch12}).
\end{proof}

\section{Classical flag varieties, Gushel--Mukai varieties, and proof of Theorem A and Corollary C}

Passing to a finite extension of \(k\), \(G\) splits and \(G/P\) decomposes as a finite product \(\prod_\iota G_\iota / P_\iota\) of partial flag varieties of split simple classical groups of types \(A_n, B_n, C_n, D_n\).

\subsection{\texorpdfstring{Scheme-theoretic realization of \texorpdfstring{\(G_\iota / P_\iota\)}{G/P} inside products of Grassmannians}{Scheme-theoretic realization of G\_\textbackslash iota / P\_\textbackslash iota inside products of Grassmannians}}

\begin{stmt}{Proposition 7.1}[Type \(A\) partial flag varieties, with and without redundant top dual factor]
Let \(V = k^n\) and \(0 < d_1 < \cdots < d_r < n\) (\(r \ge 2\)).

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  On the product of Grassmannians
  \[\mathcal{G}_A := \operatorname{Gr}(d_1, V) \times \prod_{j=2}^{r-1} \big(\operatorname{Gr}(d_j, V) \times \operatorname{Gr}(n - d_j, V^*)\big) \times \operatorname{Gr}(n - d_r, V^*)\]
  with points \((V_1; V_2, W_2; \dots; V_{r-1}, W_{r-1}; W_r)\), the canonical section \(s_A\) of
  \[\mathcal{F}_A := \left(\bigoplus_{j=2}^{r-1} \mathcal{E}_{V_j}^* \boxtimes \mathcal{E}_{W_j}^*\right) \;\oplus\; \left(\bigoplus_{j=1}^{r-1} \mathcal{E}_{V_j}^* \boxtimes \mathcal{E}_{W_{j+1}}^*\right)\]
  imposing \(\langle V_j, W_j \rangle = 0\) (\(2 \le j \le r - 1\)) and \(\langle V_j, W_{j+1} \rangle = 0\) (\(1 \le j \le r - 1\)) cuts out \(\mathrm{Fl}(d_1, \dots, d_r; n)\) scheme-theoretically of exact codimension \(\operatorname{rank}(\mathcal{F}_A)\).
\item
  On the product of Grassmannians
  \[\widetilde{\mathcal{G}}_A := \operatorname{Gr}(d_1, V) \times \prod_{j=2}^r \big(\operatorname{Gr}(d_j, V) \times \operatorname{Gr}(n - d_j, V^*)\big)\]
  with points \((V_1; V_2, W_2; \dots; V_r, W_r)\), the canonical section \(\tilde s_A\) of
  \[\widetilde{\mathcal{F}}_A := \left(\bigoplus_{j=2}^r \mathcal{E}_{V_j}^* \boxtimes \mathcal{E}_{W_j}^*\right) \;\oplus\; \left(\bigoplus_{j=1}^{r-1} \mathcal{E}_{V_j}^* \boxtimes \mathcal{E}_{W_{j+1}}^*\right)\]
  imposing \(\langle V_j, W_j \rangle = 0\) (\(2 \le j \le r\)) and \(\langle V_j, W_{j+1} \rangle = 0\) (\(1 \le j \le r - 1\)) likewise cuts out \(\mathrm{Fl}(d_1, \dots, d_r; n)\) scheme-theoretically of exact codimension \(\operatorname{rank}(\widetilde{\mathcal{F}}_A)\).
\end{enumerate}
\end{stmt}

\begin{proof}
In both cases, geometrically the equations force \(W_j = V_j^\perp\) (\(2 \le j \le r\), setting \(V_r := W_r^\perp\) in (1)) and \(V_1 \subset \cdots \subset V_r\). In (1),
\begin{align*}\dim \mathcal{G}_A - \operatorname{rank}(\mathcal{F}_A) &= \sum_{j=1}^r d_j(n - d_j) - \sum_{j=1}^{r-1} d_j(n - d_{j+1}) \\ &= \sum_{j=1}^{r-1} d_j(d_{j+1} - d_j) + d_r(n - d_r) = \dim \mathrm{Fl}(d_1, \dots, d_r; n),\end{align*}
and in (2) adding the factor \(\operatorname{Gr}(d_r, V)\) increases \(\dim\) by \(d_r(n - d_r)\) and adding \(\mathcal{E}_{V_r}^* \boxtimes \mathcal{E}_{W_r}^*\) increases \(\operatorname{rank}\) by \(d_r(n - d_r)\), leaving the difference unchanged. At any point \(x\) of the zero locus, linearizing \(\langle V_j, W_j \rangle = 0\) forces \(\dot W_j = -\dot V_j^*\) under the canonical transpose isomorphism \(T_{V_j^\perp}\operatorname{Gr}(n - d_j, V^*) = \operatorname{Hom}(V_j^\perp, V_j^*) \cong \operatorname{Hom}(V_j, V/V_j) = T_{V_j}\operatorname{Gr}(d_j, V)\) (in (1), set \(\dot V_r := -\dot W_r^*\)). Substituting \(\dot W_{j+1} = -\dot V_{j+1}^*\) into the linearization of \(\langle V_j, W_{j+1} \rangle = 0\) yields \(\dot V_j(v) \equiv \dot V_{j+1}(v) \pmod{V_{j+1}}\) for all \(v \in V_j\), which is precisely \(T_x \mathrm{Fl}(d_1, \dots, d_r; n)\). Hence both zero loci are smooth and scheme-theoretically isomorphic to \(\mathrm{Fl}(d_1, \dots, d_r; n)\).
\end{proof}

We now list the realizations for all four classical types:

\begin{itemize}
\tightlist
\item
  \textbf{Type \(A_{n-1}\):} For \(r = 1\), \(\mathrm{Fl}(d_1; n) = \operatorname{Gr}(d_1, n)\). For \(r \ge 2\), use Proposition 7.1(1). Since \(\det(\mathcal{E}_{W_r}^*) \cong \det(V/V_r) \cong \mathcal{O}_{\mathrm{Pl}, V_r}(1)\), every globally generated line bundle \(\mathcal{O}(a_1, \dots, a_r)\) (\(a_j \ge 0\)) is the restriction of a nonnegative Pl\"ucker line bundle on \(\mathcal{G}_A\).
\item
  \textbf{Type \(C_m\) (\(\mathrm{IFl}(d_1, \dots, d_r; 2m)\), \(0 < d_1 < \cdots < d_r \le m\)):} If \(r = 1\) and \(d_1 = 1\), \(\operatorname{IGr}(1, 2m) = \mathbb{P}^{2m-1}\) is already a projective space (no \(\bigwedge^2 \mathcal{E}^*\) summand needed). If \(r = 1\) and \(d_1 \ge 2\), \(\operatorname{IGr}(d_1, 2m) = Z(\omega) \subset \operatorname{Gr}(d_1, k^{2m})\) for \(\omega \in H^0(\operatorname{Gr}(d_1, k^{2m}), \bigwedge^2 \mathcal{E}^*)\). For \(r \ge 2\) (so \(d_r \ge 2\)), take \(\mathcal{G}_C := \widetilde{\mathcal{G}}_A\) (Proposition 7.1(2)) and \(\mathcal{F}_C := \widetilde{\mathcal{F}}_A \oplus \bigwedge^2 \mathcal{E}_{V_r}^*\) with \(s_C = (\tilde s_A, \omega|_{V_r})\). Linearizing \(\omega|_{V_r} = 0\) at an isotropic \(V_r \subset V_r^{\perp_\omega}\) gives \(\omega(\dot V_r(u), v) + \omega(u, \dot V_r(v)) = 0\), which surjects onto \(\bigwedge^2 V_r^*\) since \(\omega\) identifies \(V / V_r^{\perp_\omega} \xrightarrow{\sim} V_r^*\). Thus \(Z(s_C) \cong \mathrm{IFl}(d_1, \dots, d_r; 2m)\) scheme-theoretically of codimension \(\operatorname{rank}(\mathcal{F}_C)\), and every globally generated line bundle is a nonnegative Pl\"ucker restriction.
\item
  \textbf{Types \(B_m\) (\(n = 2m+1\)) and \(D_m\) (\(n = 2m\), \(m \ge 3\)):} Replacing \(\bigwedge^2 \mathcal{E}_{V_r}^*\) and \(\omega|_{V_r} = 0\) by \(\operatorname{Sym}^2 \mathcal{E}_{V_r}^*\) and \(Q|_{V_r} = 0\) for a nondegenerate symmetric form \(Q\) on \(V = k^n\) yields \(\mathcal{G}_{B/D}\), \(\mathcal{F}_{B/D}\), and \(s_{B/D}\) cutting out \(\mathrm{OFl}(d_1, \dots, d_r; n)\) scheme-theoretically of codimension \(\operatorname{rank}(\mathcal{F}_{B/D})\) (linearizing \(Q|_{V_r} = 0\) surjects onto \(\operatorname{Sym}^2 V_r^*\) since \(Q\) identifies \(V / V_r^{\perp_Q} \xrightarrow{\sim} V_r^*\)).

  \begin{itemize}
  \tightlist
  \item
    For \textbf{Type \(B_m\)}, \(\mathrm{OFl}(d_1, \dots, d_r; 2m+1)\) is connected, \(\omega_{d_j} = \mathcal{O}_{\mathrm{Pl}, V_j}(1)\) for \(d_j \le m - 1\), and \(2\omega_m = \mathcal{O}_{\mathrm{Pl}, V_r}(1)\) when \(d_r = m\), so \(\mathcal{L}^{\otimes 2}\) is a nonnegative Pl\"ucker line bundle for every globally generated \(\mathcal{L}\).
  \item
    For \textbf{Type \(D_m\)}, let \(I \subset \{1, \dots, m\}\) be the set of Dynkin nodes omitted by \(P\):

    \begin{itemize}
    \tightlist
    \item
      if \(I \cap \{m-1, m\} = \emptyset\), \(G/P = \mathrm{OFl}(d_1, \dots, d_r; 2m)\) is connected and every \(\omega_{d_j} = \mathcal{O}_{\mathrm{Pl}, V_j}(1)\);
    \item
      if \(|I \cap \{m-1, m\}| = 1\), \(\mathrm{OFl}(d_1, \dots, d_{r-1}, m; 2m) = \mathrm{OFl}^+ \sqcup \mathrm{OFl}^-\) is the disjoint union of two smooth connected components, \(G/P \cong \mathrm{OFl}^+\) (or \(\mathrm{OFl}^-\)), and \(2\omega_m = \mathcal{O}_{\mathrm{Pl}, V_r}(1)\) on \(\mathrm{OFl}^+\) (resp. \(2\omega_{m-1} = \mathcal{O}_{\mathrm{Pl}, V_r}(1)\) on \(\mathrm{OFl}^-\)), so \(\mathcal{L}^{\otimes 2}\) is a nonnegative Pl\"ucker restriction;
    \item
      if \(\{m-1, m\} \subset I\), \(\mathrm{OFl}(d_1, \dots, d_{r-1}, m-1, m; 2m) = \mathrm{OFl}^+ \sqcup \mathrm{OFl}^-\) has two smooth connected components both isomorphic to \(G/P\) (forgetting \(V_m\)). On \(\mathrm{OFl}^+\) we have \(\mathcal{O}_{\mathrm{Pl}, V_{m-1}}(1) = \omega_{m-1} + \omega_m\) and \(\mathcal{O}_{\mathrm{Pl}, V_m}(1) = 2\omega_m\), so for \(\mathcal{L} = \mathcal{O}(\sum c_j \omega_{d_j} + a \omega_{m-1} + b \omega_m)\) with \(b \ge a\), \(\mathcal{L}^{\otimes 2}\) is the restriction of the nonnegative Pl\"ucker bundle with exponents \((2c_j, 2a, b - a)\); symmetrically on \(\mathrm{OFl}^-\) when \(a \ge b\).
    \end{itemize}
  \end{itemize}
\end{itemize}

\subsection{Proof of Theorem A}

\begin{proof}[Proof of Theorem A]
Replace \(k\) by a finite extension splitting \(G, P, T\) and all factors, and set \(B := (\prod_\iota \mathcal{G}_\iota) \times T\), choosing the connected component \(C_0 := (G/P) \times T\) of \(Z(s_{\mathrm{flag}}) = (\prod_\iota Z(s_\iota)) \times T\) (selecting \(\mathrm{OFl}^+\) when \(b_r \ge a_r\) and \(\mathrm{OFl}^-\) when \(a_r \ge b_r\) on each Type \(D_m\) factor omitting both spinor nodes). Replacing each defining section \(F_r \in H^0(C_0, \mathcal{L}_r)\) (\(1 \le r \le c\)) of \(X\) by \(F_r^2 \in H^0(C_0, \mathcal{L}_r^{\otimes 2})\) leaves the set-theoretic complete intersection \(X \subset C_0\) unchanged, and by \S{}7.1 each \(\mathcal{L}_r^{\otimes 2}\) is the restriction of a nontrivial line bundle \(\widetilde{\mathcal{L}}_r = (\boxtimes_\iota \mathcal{L}_{\mathrm{Pl}, r, \iota}) \boxtimes \mathcal{L}_{T, r}^{\otimes 2}\) on \(B\).

Because we are in characteristic \(0\), by the Borel--Weil theorem \(H^0(G_\iota / P_\iota, \mathcal{L}_{\mathrm{Pl}, r, \iota})\) is an irreducible \(G_\iota\)-representation, and the \(G_\iota\)-equivariant restriction map \(H^0(\mathcal{G}_\iota, \mathcal{L}_{\mathrm{Pl}, r, \iota}) \to H^0(G_\iota / P_\iota, \mathcal{L}_{\mathrm{Pl}, r, \iota})\) is nonzero (since \(\mathcal{L}_{\mathrm{Pl}, r, \iota}\) is globally generated), hence surjective by Schur\textquotesingle s lemma. Taking tensor products over all factors \(\iota\) and \(H^0(T, \mathcal{L}_{T, r}^{\otimes 2})\), the restriction map \(H^0(B, \widetilde{\mathcal{L}}_r) \to H^0(C_0, \mathcal{L}_r^{\otimes 2})\) is surjective for every \(r = 1, \dots, c\). Lift each \(F_r^2\) to a global section \(\widetilde{F}_r \in H^0(B, \widetilde{\mathcal{L}}_r)\).

Then the global section \(s := (s_{\mathrm{flag}}, \widetilde{F}_1, \dots, \widetilde{F}_c)\) of \(\mathcal{F} := \mathcal{F}_{\mathrm{flag}} \oplus \bigoplus_{r=1}^c \widetilde{\mathcal{L}}_r\) on \(B\) satisfies \(Z(s)_{\mathrm{red}} \cap C_0 = X\), so \(X\) is a union of connected components of \(Z(s)_{\mathrm{red}}\) that is smooth of pure codimension \(\operatorname{rank}(\mathcal{F}_{\mathrm{flag}}) + c = \operatorname{rank}(\mathcal{F})\) in \(B\) (while the disjoint complement \(X' := Z(s)_{\mathrm{red}} \setminus X\) lies in the other connected components of \(Z(s_{\mathrm{flag}})\) and requires no smoothness or codimension hypothesis). Applying Theorem B directly to \((B, \mathcal{F}, s, X)\) proves Theorem A.
\end{proof}

\subsection{Special Gushel--Mukai varieties and proof of Corollary C}

By the classification of Debarre--Kuznetsov \cite{DK18}, a smooth Gushel--Mukai variety \(X\) of dimension \(n \in \{2, 3, 4, 5, 6\}\) over \(k\) (after passing to a finite extension of \(k\) splitting the ambient Grassmannian and double-cover structure) is either \textbf{ordinary} (\(2 \le n \le 5\))---a smooth complete intersection of \(\operatorname{Gr}(2, 5)\) with \(5 - n\) hyperplanes and a quadric (covered directly by Theorem A)---or \textbf{special} (\(2 \le n \le 6\)), namely a smooth double cover \(X \to M\) of a smooth linear section \(M = \operatorname{Gr}(2, 5) \cap H_1 \cap \cdots \cap H_{6 - n}\) (\(c := 6 - n \in \{0, 1, 2, 3, 4\}\), \(H_r = \{L_r(p_{ij}) = 0\} \in |\mathcal{O}_{\mathrm{Pl}}(1)|\)) branched along a smooth quadric section \(M \cap \{Q(p_{ij}) = 0\}\) (\(Q \in |\mathcal{O}_{\mathrm{Pl}}(2)|\)). We prove weight-monodromy for special Gushel--Mukai varieties by running our method on a smooth projective toric \(\mathbb{P}^1\)-bundle with the anti-symmetric \(S_2\)-linearization on \(\mathcal{O}(1, 1)\).

\begin{stmt}{Proposition 7.2}[Special Gushel--Mukai varieties]
Every smooth special Gushel--Mukai variety \(X\) over a \(p\)-adic local field \(k\) (in every dimension \(2 \le n \le 6\)) satisfies Deligne\textquotesingle s \(\ell\)-adic weight-monodromy conjecture in every cohomological degree.
\end{stmt}

\begin{proof}
Replacing \(k\) by a finite extension, we may assume \(X \to M \subset \operatorname{Gr}(2, 5)\) and its defining equations \(L_1, \dots, L_c, Q\) are defined over \(k\). Let \(\mathcal{P} := \operatorname{Proj}_{\operatorname{Gr}(2,5)} \operatorname{Sym}^\bullet(\mathcal{O}_{\mathrm{Pl}}(1) \oplus \mathcal{O})\) with Serre twisting sheaf \(\mathcal{O}_{\mathcal{P}}(1)\), global section \(w \in H^0(\mathcal{P}, \mathcal{O}_{\mathcal{P}}(1))\) coming from \(\mathcal{O}\), and section \(z \in H^0(\mathcal{P}, \mathcal{O}_{\mathcal{P}}(1) \otimes \pi_{\mathcal{P}}^* \mathcal{O}_{\mathrm{Pl}}(-1))\) vanishing along the infinity section \(S_{\infty, \mathcal{P}} = \operatorname{Proj}(\mathcal{O})\). Then \(X \subset \mathcal{P}\) is cut out smoothly of codimension \(c + 1\) by \(s_0 := w^2 - (\pi_{\mathcal{P}}^* Q) z^2 \in H^0(\mathcal{P}, \mathcal{O}_{\mathcal{P}}(2))\) and \(\pi_{\mathcal{P}}^* L_r \in H^0(\mathcal{P}, \pi_{\mathcal{P}}^* \mathcal{O}_{\mathrm{Pl}}(1))\) (\(1 \le r \le c\)); since \(w\) is nowhere vanishing on \(S_{\infty, \mathcal{P}} = \{z = 0\}\), \(X\) is disjoint from \(S_{\infty, \mathcal{P}}\).

Set \(W_0 := \mathbb{P}^4 \times \mathbb{P}^4\), \(\mathcal{L}_0 := \mathcal{O}_{W_0}(1, 1)\), and consider the smooth projective toric variety of dimension \(N = 9\):
\[W' := \operatorname{Proj}_{W_0} \operatorname{Sym}^\bullet(\mathcal{L}_0 \oplus \mathcal{O}_{W_0}) \xrightarrow{\;p\;} W_0.\]
Equip \(W'\) with the \(S_2\)-involution \(\sigma_{\mathrm{anti}}\) lifting the factor-swap \(\sigma(x, y) = (y, x)\) on \(W_0\) via the \textbf{anti-symmetric} \(S_2\)-linearization on \(\mathcal{L}_0 = \mathcal{O}_{W_0}(1, 1)\) (acting on global sections \(f(x, y) \in H^0(W_0, \mathcal{L}_0)\) by \((\sigma_{\mathrm{anti}}^* f)(x, y) = -f(y, x)\), and acting trivially on the \(\mathcal{O}_{W_0}\)-summand). Because \(p_{ij}(x, y) = x_i y_j - x_j y_i\) is skew-symmetric in \((x, y)\), we have
\[\sigma_{\mathrm{anti}}^*(p_{ij}) = +p_{ij} \qquad \text{for all } 0 \le i < j \le 4.\]
Let \(w' \in H^0(W', \mathcal{O}_{W'}(1))\) and \(z' \in H^0(W', \mathcal{O}_{W'}(1) \otimes p^* \mathcal{L}_0^{-1})\) (vanishing along \(S_\infty := \{z' = 0\} \subset W'\)). Pulling back \(Q(p_{ij}) \in H^0(W_0, \mathcal{L}_0^{\otimes 2})\) and \(L_r(p_{ij}) \in H^0(W_0, \mathcal{L}_0)\) defines \(\sigma_{\mathrm{anti}}\)-invariant global sections \(s'_0 := (w')^2 - (p^* Q)(z')^2 \in H^0(W', \mathcal{O}_{W'}(2))\) and \(s'_r := p^* L_r \in H^0(W', p^* \mathcal{L}_0)\) (\(1 \le r \le c\)) cutting out a \(\sigma_{\mathrm{anti}}\)-invariant closed subscheme \(\overline{X} \subset W'\). Both \(\mathcal{O}_{W'}(2)\) and \(p^* \mathcal{L}_0\) are base-point-free toric line bundles on \(W'\), and normalizing \(w'\) to have integral norm \(1\) on \(S_\infty\) gives \(\|s'_0\| = 1\) everywhere on \(S_\infty\).

To resolve the rational map \(W' \dashrightarrow \mathcal{P}\), let \(\Delta_{\mathrm{diag}} \subset W_0\) denote the diagonal, let \(\mu_0 : \widetilde{W} := \mathrm{Bl}_{\Delta_{\mathrm{diag}}}(W_0) \to W_0\) be the blowup with exceptional divisor \(E_{\widetilde{W}}\) and projection \(\pi_B : \widetilde{W} \to \operatorname{Gr}(2, 5)\), so that \(\mu_0^* \mathcal{L}_0 \cong \pi_B^* \mathcal{O}_{\mathrm{Pl}}(1) \otimes \mathcal{O}(E_{\widetilde{W}})\) via \(p_{ij}^{\mathrm{lift}} = e \cdot p_{ij}^{\mathrm{Gr}}\) (for a local defining equation \(e\) of \(E_{\widetilde{W}}\)). Set \(\mathcal{P}_{\widetilde{W}} := \widetilde{W} \times_{\operatorname{Gr}(2,5)} \mathcal{P}\) with projections \(\mathrm{pr}_{\mathcal{P}} : \mathcal{P}_{\widetilde{W}} \to \mathcal{P}\) and \(\mathrm{pr}_{\widetilde{W}} : \mathcal{P}_{\widetilde{W}} \to \widetilde{W}\), and set \(W'_{\widetilde{W}} := \widetilde{W} \times_{W_0} W'\). On \(W'_{\widetilde{W}} \setminus \{z' = 0\}\) and \(\mathcal{P}_{\widetilde{W}} \setminus \{z = 0\}\), the rational map \(\mathcal{P}_{\widetilde{W}} \dashrightarrow W'_{\widetilde{W}}\) given in fiber coordinates by \([z : w] \mapsto [z' : w'] = [z : e w]\) identifies the affine coordinate \(w' / (p_{01}^{\mathrm{lift}} z')\) with \(w / (p_{01}^{\mathrm{Gr}} z)\). Because \(\sigma_{\mathrm{anti}}\) leaves both \(w'\) and \(p_{01}^{\mathrm{lift}} z'\) invariant, \(\sigma_{\mathrm{anti}}\) acts \textbf{trivially} on the \(\mathbb{P}^1\)-fibers of \(\mathrm{pr}_{\widetilde{W}} : \mathcal{P}_{\widetilde{W}} \to \widetilde{W}\) and \textbf{trivially} on \(X\) (it does not induce the deck involution of \(X \to M\)). The indeterminacy locus of \(\mathcal{P}_{\widetilde{W}} \dashrightarrow W'_{\widetilde{W}}\) is the smooth \(\sigma_{\mathrm{anti}}\)-invariant codimension-\(2\) center \(\Sigma_0 := \mathrm{pr}_{\widetilde{W}}^{-1}(E_{\widetilde{W}}) \cap \{z = 0\} \subset \mathcal{P}_{\widetilde{W}}\), which is disjoint from \(\widehat{X} := \mathrm{pr}_{\mathcal{P}}^{-1}(X) \subset \mathcal{P}_{\widetilde{W}}\) (since \(z\) never vanishes on \(\widehat{X}\)). Blowing up \(\mathcal{P}_{\widetilde{W}}\) along \(\Sigma_0\) produces a smooth projective \(\sigma_{\mathrm{anti}}\)-equivariant resolution \(\mu' : \widetilde{W}'' := \mathrm{Bl}_{\Sigma_0}(\mathcal{P}_{\widetilde{W}}) \to W'\) that is an isomorphism off \(p^{-1}(\Delta_{\mathrm{diag}})\) and contains \(\widehat{X}\) unmodified, with \((\mu')^*(s'_0) = e^2 s_0\) on \(\mathcal{P}_{\widetilde{W}} \setminus \Sigma_0\).

We verify the three steps of our proof on \((W', \widetilde{W}'', \overline{X})\):

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \emph{Sign vanishing and Vandermonde isolation:} On \(W'\), \(p_{ij}|_{\Delta_{\mathrm{diag}}} = 0\) forces \(s'_0|_{\Delta_{\mathrm{diag}}} = (w')^2 = 0\), so \((\overline{X} \cap p^{-1}(\Delta_{\mathrm{diag}}))_{\mathrm{red}} = \Delta_{\mathrm{diag}} \times \{w' = 0\}\) is fixed pointwise by \(\sigma_{\mathrm{anti}}\) (since \(\sigma_{\mathrm{anti}}\) fixes \(\Delta_{\mathrm{diag}}\) pointwise and acts on the fiber of \(W'\) over \(\Delta_{\mathrm{diag}}\) by \([z' : w'] \mapsto [-z' : w']\), which fixes \([1 : 0]\)). Similarly, \(E := \widehat{X} \cap \mathrm{pr}_{\widetilde{W}}^{-1}(E_{\widetilde{W}})\) is fixed pointwise by \(\sigma_{\mathrm{anti}}\) because \(\sigma_{\mathrm{anti}}\) fixes \(E_{\widetilde{W}} = \mathbb{P}(\mathcal{E}) \subset \widetilde{W}\) pointwise and acts trivially on the \(\mathbb{P}^1\)-fibers of \(\mathrm{pr}_{\widetilde{W}} : \mathcal{P}_{\widetilde{W}} \to \widetilde{W}\). Finally, let \(E'' \subset \widetilde{W}''\) denote the strict transform of \(\mathrm{pr}_{\widetilde{W}}^{-1}(E_{\widetilde{W}})\), and let us determine \((Z'_E)_{\mathrm{red}} := (\mu')^{-1}(\Delta_{\mathrm{diag}} \times \{w' = 0\})_{\mathrm{red}} \subset \widetilde{W}''\). Near \(\Sigma_0\) (where \(w \neq 0\)), \(\widetilde{W}''\) is locally cut out in \(\mathcal{P}_{\widetilde{W}} \times \mathbb{P}^1_{[\alpha : \beta]}\) by \(\alpha e = \beta z\), and the resolved morphism \(\mu'\) sends \([\alpha : \beta]\) to \([z' : w'] = [\alpha : \beta w]\). Because \(\sigma_{\mathrm{anti}}\) acts by \(-1\) on the normal direction to \(E_{\widetilde{W}}\) (so an anti-invariant local defining equation \(e\) of \(E_{\widetilde{W}}\) can be chosen) and trivially on the normal direction to \(\{z = 0\}\), it acts on \(E_{\Sigma_0}\) by \([\alpha : \beta] \mapsto [-\alpha : \beta]\). The condition \(w' = 0\) on \(E_{\Sigma_0}\) cuts out precisely \(\{\beta = 0\} = \{[\alpha : \beta] = [1 : 0]\} = E_{\Sigma_0} \cap E''\). Thus \((Z'_E)_{\mathrm{red}} = E''\), which is fixed pointwise by \(\sigma_{\mathrm{anti}}\) (as \([-1 : 0] = [1 : 0]\)). By nilpotent invariance, \(H^*(\overline{X} \cap p^{-1}(\Delta_{\mathrm{diag}}), \mathbb{Q}_\ell)^{\operatorname{sgn}} = H^*(E, \mathbb{Q}_\ell)^{\operatorname{sgn}} = H^*(Z'_E, \mathbb{Q}_\ell)^{\operatorname{sgn}} = 0\). Since \(\mathrm{pr}_{\mathcal{P}}|_{\widehat{X}} : \widehat{X} = X \times_{\operatorname{Gr}(2,5)} \mathbb{P}(\mathcal{E})^2 \to X\) is a \(\mathbb{P}^1 \times \mathbb{P}^1\)-bundle on which \(\sigma_{\mathrm{anti}}\) swaps the two \(\mathbb{P}^1\)-factors while acting trivially on \(X\), Proposition 3.3 holds verbatim with \((\mathrm{pr}_{\mathcal{P}}|_{\widehat{X}})_*(\Delta_2^2) = -2 \neq 0\).
\item
  \emph{Characteristic-\(p\) Bertini smoothing on \(W'_{F_\rho}\):} Because \(|\mathcal{O}_{W'}(1)|\) embeds \(W' \setminus S_\infty\) as a \textbf{locally closed} subvariety of \(\mathbb{P}^{25}\) (contracting \(S_\infty\) to the cone vertex), \(\mathcal{O}_{W'}(2 p^\kappa)\) is \(1\)-jet surjective at every point of \(W' \setminus S_\infty\) (in all \(9\) tangent directions), while \(p^* \mathcal{L}_0^{\otimes p^\kappa}\) is \(1\)-jet surjective along all \(8\) base directions of \(W_0\). In the affine space \(V := H^0(W'_{F_\rho}, \mathcal{O}_{W'}(2 p^\kappa)) \times H^0(W'_{F_\rho}, p^* \mathcal{L}_0^{\otimes p^\kappa})^c\), let \(\mathcal{Z}^\circ \subset (W'_{F_\rho} \setminus S_\infty) \times_{F_\rho} V\) be the \(F_\rho\)-defined closed singular incidence locus over the non-proper open \(W'_{F_\rho} \setminus S_\infty\), and let \(\overline{B^\circ} \subset V\) be the Zariski closure (scheme-theoretic image) of its projection to \(V\). Over \(\bar F_\rho\), the exact Jacobian codimension count of Theorem 4.1 gives codimension \(|S| + 8\) over \(W_0\) (dim \(8\)) when \(0 \notin S\), and \(|S| + 9\) over \(W' \setminus S_\infty\) (dim \(9\)) when \(0 \in S\), yielding \(\dim \overline{B^\circ} \le \dim V - 1\). Hence \(\Omega := V \setminus \overline{B^\circ}\) is a nonempty Zariski-open subset defined over \(F_\rho\). Since \(\|s'_0\| = 1\) on \(S_\infty\), the tilted section \(h_0\) and any \(t\)-adically close perturbation \(\tilde h_0\) satisfy \(\|\tilde h_0\| = 1 > 0\) on \(S_\infty\), so \(Y = \{\tilde h_0 = \tilde h_1 = \cdots = \tilde h_c = 0\} \subset W'_{F_\rho}\) is disjoint from \(S_\infty\); picking \((\tilde h_0, \dots, \tilde h_c) \in \Omega(F_\rho)\) in the \(t\)-adic ball yields a smooth complete intersection \(Y \subset W'_{F_\rho}\) of pure codimension \(c + 1\).
\item
  \emph{Three-step Kummer invariance and injection:} Since \(\mathcal{O}_{W'}(2)\) and \(p^* \mathcal{L}_0\) are base-point-free toric line bundles on the smooth projective toric variety \(W'\), Proposition 5.4 (with Step 2 above replacing Theorem 4.1 and Corollary 4.2 in Proposition 5.4 Steps 2--3), Theorem 6.1, and Lemma 2.1 apply verbatim, establishing Deligne\textquotesingle s \(\ell\)-adic weight-monodromy conjecture for \(H^i(X_{\bar k}, \overline{\mathbb{Q}}_\ell)\) for every \(i \ge 0\). \qedhere
\end{enumerate}
\end{proof}

\begin{proof}[Proof of Corollary C]
Part (1) is immediate from Theorem A (with \(u = 0\)). For (2), a \(d\)-plane \(V \in \operatorname{Gr}(d, n)\) lies in \(Z = \{P_1 = \cdots = P_r = 0\} \subset \mathbb{P}^{n-1}\) (\(\deg P_i = d_i\)) if and only if the global section \((P_1, \dots, P_r)\) of \(\mathcal{F} := \bigoplus_{i=1}^r \operatorname{Sym}^{d_i}(\mathcal{E}^*)\) vanishes at \(V\); when \(F_{d-1}(Z)\) is smooth of expected codimension \(\sum_{i=1}^r \binom{d_i + d - 1}{d - 1} = \operatorname{rank}(\mathcal{F})\), Theorem B applies directly. For (3), smooth ordinary Gushel--Mukai varieties (\(2 \le n \le 5\)) are covered by Theorem A, smooth special Gushel--Mukai varieties (\(2 \le n \le 6\)) by Proposition 7.2, and smooth Debarre--Voisin fourfolds (zero loci of sections of \(\bigwedge^3 \mathcal{E}^*\) of codimension \(20\) on \(\operatorname{Gr}(6, 10)\)) by Theorem B with \(\lambda = (1, 1, 1)\).
\end{proof}

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author assumes full responsibility for the correctness of this manuscript.

\end{document}